\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.75in,textheight=8.85in,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{needspace}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Orthogonal boxes and the perfection rank of Delaunay polytopes: A conceptual proof of the classification of perfect Delaunay polytopes through dimension six},
            pdfauthor={Jiewen Wang},
            pdfsubject={Discrete geometry and lattices},bookmarksnumbered=true}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Span}{span}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}

\newcommand{\papersubtitle}{A conceptual proof of the classification\\
  of perfect Delaunay polytopes through dimension six}
\title[Orthogonal boxes and perfection rank]
  {Orthogonal boxes and the perfection rank\\of Delaunay polytopes\\[.4em]
   {\normalfont\itshape\papersubtitle}}
\author{Jiewen Wang}
\date{}

\begin{document}

\begin{abstract}
We bound the perfection rank of a Delaunay polytope whose vertices
include the corners of an orthogonal box of dimension $q$ and
codimension $d$. For $d\ge4$ the rank is at least
$q-2^{d-1}+\binom d2+\varepsilon$, where $\varepsilon$ is zero if
the circumcentre lies in the affine span of the box and one otherwise.
This linear bound is attained whenever it is positive. We parametrise
all cases of equality in the bound for a specified box.
For each $d\ge4$ we determine the largest possible $q$ among
polytopes of perfection rank one.
We also give a new proof of the classification of perfect Delaunay
polytopes through dimension six and of the centrally symmetric ones
in dimension seven. The proof uses no computer enumeration.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

For the symmetric group $S_n$, Ayyer and Prasad
\cite[Question~7.1]{AP} ask for the maximum dimension of an
irreducible complex representation, the partitions of $n$ attaining
it and the distribution of dimensions under the uniform and
Plancherel measures. These questions led me to study lattice points
on empty spheres.

I developed this theory with GPT-6.3 Astra. Drawing on my experience,
I suggested which parameters to vary and which ideas from other fields
to try. The model ran computational experiments and helped develop
conjectures and proofs. We began with orthogonal boxes of codimension
four and then let the codimension vary.

Suppose the vertices of a $(q+d)$-dimensional Delaunay polytope
include the corners of a $q$-dimensional orthogonal box. Take a
corner as the origin and use the $q$ edge vectors of the box at
that corner to define coordinates $x_1,\ldots,x_q$.
What is the dimension of the space of real polynomials of degree
at most two vanishing on all vertices of the polytope?

This dimension is the perfection rank $\rho$. We give an upper bound
for $q-\rho$ that depends only on $d$. For $d\ge4$ we project the
ambient lattice along the box edges. Reflection in the centroid
of four points reduces the rank estimate to counting residue
classes modulo two in the projected lattice. When the resulting
linear bound is attained, we determine the projected lattice and
the vertex projections. We then parametrise all equality cases
for the specified box.

A Delaunay polytope is perfect if its perfection rank is one.
For fixed codimension $d\ge4$, the maximum box dimension among
perfect polytopes is $2^{d-1}-\binom d2+1$. Among those without
central symmetry it is $2^{d-1}-\binom d2$ (Corollary~\ref{cor:sharpness}).

Combining the bounds for $d\le3$ with the equality cases for $d=4$,
we recover two known classifications \cite{DD03,DS17} without
enumerating polytopes or extreme rays
(Corollary~\ref{cor:low}). Up to similarity, the only perfect Delaunay
polytopes through dimension six are the segment and the six-dimensional
Schl\"afli polytope~$2_{21}$. In dimension seven the only centrally
symmetric one is the Gosset polytope~$3_{21}$.

\Needspace{9\baselineskip}
\section{The rank bound and the fibres of the projection}\label{sec:fibres}

Let $\Lambda\subset\RR^r$ be a lattice of rank $r\ge1$, the integer
span of a basis of $\RR^r$. A sphere is \emph{empty} if its open ball
contains no lattice point. Let $V$ be the set of all lattice points
on an empty sphere with centre $c$. If $V$ affinely spans $\RR^r$,
its convex hull $P=\conv V$ is a \emph{Delaunay polytope}. Each
point of $V$ is a vertex, by strict convexity of the ball.

The \emph{perfection rank} of $P$ \cite[Definition~3.1]{DS17} is
\[
 \rho=\rho(P)=\dim_{\RR}
   \{J\in\RR[z_1,\ldots,z_r]_{\le 2}\mid J|_V=0\}.
\]
The sphere equation gives $\rho\ge1$. We call $P$ \emph{perfect}
if $\rho=1$. For methods of computing the rank from a given vertex
set, see Dutour Sikiri\'c and Grishukhin \cite{DG07}.

\subsection*{The rank bound}
By a \emph{box in $P$} we mean an orthogonal box all of whose
corners belong to $V$. We allow unequal side lengths and do
not require the edges of the box to be edges of $P$.
For a specified box, translate one of its corners to $0$, retaining
the names $P,V,c$, and order the incident edge vectors
$b_1,\ldots,b_q$. Conversely, at any vertex translated to $0$,
pairwise orthogonal $b_1,\ldots,b_q\in V\setminus\{0\}$ determine
a box. Indeed, each subset sum is a lattice point on the sphere, since
\[
 \Big\|\sum_{a\in I}b_a\Big\|^2
   =\sum_{a\in I}\|b_a\|^2
   =2\Big\langle c,\sum_{a\in I}b_a\Big\rangle .
\]
For $q=0$ the box consists of a single vertex. Using subscripts
on $\mathbf1$ to denote indicators, put
\[
 W=\Span_{\RR}\{b_1,\ldots,b_q\},\qquad
 d=r-q,\qquad \varepsilon=\mathbf 1_{\{c\notin W\}} .
\]
Let $\pi$ be the orthogonal projection onto $W^\perp$. Write
$L=\pi\Lambda$ and $g(t)=2\langle\pi c,t\rangle$ for $t\in W^\perp$.
For $d\ge4$ put $H_d=2^{d-1}-\binom d2$.

\Needspace{7\baselineskip}

\begin{theorem}[Rank bound]\label{thm:rank}
For every choice of a box in $P$,
\begin{equation}\label{eq:rank}
 \rho\ \ge\
 \begin{cases}
   r & 0\le d\le 3,\\
   \max\{1,q-H_d+\varepsilon\} & d\ge 4 .
 \end{cases}
\end{equation}
\end{theorem}

The unit cube attains the first bound. We shall study the cases
in which
\begin{equation}\label{eq:equality}
             d\ge4,\qquad \rho=q-H_d+\varepsilon .
\end{equation}

The value of $\varepsilon$ can depend on the box but is independent
of the chosen corner. To see how it relates
to central symmetry, recall that $V$ affinely spans the space, so
its circumsphere is unique.
Any central symmetry of $P$ must therefore have centre $c$,
and in particular must send $0$ to a lattice point. Conversely,
if $2c\in\Lambda$, reflection in $c$ preserves both lattice and
sphere. Thus
\begin{equation}\label{eq:centre}
 P\text{ is centrally symmetric}\quad\Longleftrightarrow\quad
 2c\in\Lambda .
\end{equation}
If $c\in W$, the centre is the midpoint of a box diagonal, so
$2c=\sum_a b_a\in\Lambda$. A proper face of a cube shows that
the converse can fail for a given box. Under~\eqref{eq:equality},
however, central symmetry forces $c\in W$ by Lemma~\ref{lem:symmetry}.

\subsection*{The case of equality}
Theorem~\ref{thm:parameters} parametrises the polytopes with a
specified box satisfying~\eqref{eq:equality}, including those
with $\rho>1$. Their vertex differences generate $\Lambda$.
In suitable real coordinates on $W^\perp$, both $L$ and $\pi V$
have explicit descriptions. Write $[d]=\{1,\ldots,d\}$,
$\mathbf1$ for the vector of ones in the space in question
and $e_i$ for the coordinate vectors.
Put
\begin{equation}\label{eq:layer}
\begin{aligned}
 L_*&=\ZZ^d+\ZZ\,\mathbf 1/2,\qquad s_\sigma=\sigma/2,\\
 \mathcal C&=\{\pm e_i\mid i\in[d]\}
             \cup\{s_\sigma\mid \sigma\in\{\pm1\}^d\}.
\end{aligned}
\end{equation}
In these coordinates $L=L_*$ and
\begin{equation}\label{eq:projection}
 \pi V=(\{0\}\cup\mathcal C)\cap\{t\mid g(t)\ge0\}.
\end{equation}
For the standard inner product $L_*=\mathsf D_d^*$ is the dual
of the root lattice $\mathsf D_d=\{v\in\ZZ^d\mid\sum_i v_i\in2\ZZ\}$.
In this metric $\mathcal C$ consists of the lattice vectors whose
Voronoi cells share a facet with that of the origin
\cite[pp.~18, 21--23]{DG04}.
The inner product on $W^\perp$ in these coordinates can vary.

\subsection*{The fibres of the projection}
For a quadratic form $Q$ we write $Q(u,v)$ for its associated
symmetric bilinear form and $Q[t]=Q(t,t)$.
Write $z=\sum_a x_a b_a+t$ in coordinates $(x,t)$, where $t=\pi z$.
Put $m_a=\|b_a\|^2$. The inner product $K$ on $W^\perp$ gives
$K[t]=\|t\|^2$.
We use the functions
\[
 f(x)=x(x-1)\quad(x\in\RR),\qquad
 h(s)=\{s\}(1-\{s\})\quad(s\in\RR/\ZZ),
\]
where $\{s\}$ is the representative of $s$ in $[0,1)$. For real
arguments of $h$ we first reduce modulo one. In particular,
\begin{equation}\label{eq:unit}
                 h(s)=|s|-s^2\qquad (|s|\le1).
\end{equation}
Using $2\langle c,b_a\rangle=m_a$, we write the sphere equation
as $F(z)=0$, where
\begin{equation}\label{eq:sphere}
 F(z)=\|z\|^2-2\langle c,z\rangle
     =K[t]-g(t)+\sum_a m_a f(x_a).
\end{equation}
Here $\varepsilon=\mathbf 1_{\{g\ne0\}}$ and emptiness means that
$F\ge0$ on $\Lambda$.

Comparing the fibres over $t$ and $-t$ gives a symmetric test for
emptiness. The sign of $g(t)$ tells us which of the two fibres
can contain vertices.

\begin{lemma}[Fibre coordinates]\label{lem:fibres}
We have $\Lambda\cap W=\sum_a\ZZ b_a$, and $L=\pi\Lambda$ is a
lattice of rank $d$ naturally isomorphic to $\Lambda/(\Lambda\cap W)$.
For $t\in L$ choose any lift $(x,t)\in\Lambda$. The residues
$p_a(t)=x_a\bmod 1$ are independent of the lift and define
homomorphisms $p_a\colon L\to\RR/\ZZ$. We have
\begin{equation}\label{eq:congruences}
 z\in\Lambda\quad\Longleftrightarrow\quad
 t\in L,\qquad x_a\bmod 1=p_a(t)\quad(1\le a\le q).
\end{equation}
Conversely, for any lattice $L$ spanning $W^\perp$ and any such
homomorphisms, \eqref{eq:congruences} defines a lattice of rank $r$.

For the remaining assertions, retain only the lattice
description~\eqref{eq:congruences}. Take any quadratic form $K$
on $W^\perp$, any linear form $g$ there and any weights $m_a>0$.
We do not yet require $K$ to be positive definite. Define $F$
by the last expression in~\eqref{eq:sphere} and put
\begin{equation}\label{eq:tight}
\begin{aligned}
 \Phi(t)&=|g(t)|+\sum_a m_a h(p_a(t)),\\
 \Delta(t)&=K[t]-\Phi(t),\qquad T=\{t\in L\mid\Delta(t)=0\}.
\end{aligned}
\end{equation}
For $t\in L$,
\[
 \min_{\substack{z\in\Lambda\\\pi z=t}}F(z)=\Delta(t)+|g(t)|-g(t),
 \qquad
 \min_{\substack{z\in\Lambda\\\pi z\in\{t,-t\}}}F(z)=\Delta(t).
\]
Hence $F\ge0$ on $\Lambda$ if and only if $\Delta\ge0$ on $L$.

Suppose $\Delta\ge0$ and $K$ is positive definite. Then $T$ is
finite and symmetric about $0$. For the set $V$ of lattice zeros
of $F$ we have
\begin{equation}\label{eq:fibres}
 \pi V=\{t\in T\mid g(t)\ge0\},\qquad T=\pi V\cup(-\pi V).
\end{equation}
The fibres are
\[
 V\cap\pi^{-1}(t)=\{(x,t)\in\Lambda\mid x\in[0,1]^q\}
 \qquad(t\in\pi V).
\]
Moreover,
\begin{equation}\label{eq:generation}
 \Span_{\ZZ}(V-V)=\Lambda\quad\Longleftrightarrow\quad
 \Span_{\ZZ} T=L .
\end{equation}
\end{lemma}

\begin{proof}
For $z=\sum_a x_a b_a\in\Lambda\cap W$, emptiness gives
\[
 0\le F\Bigl(z-\sum_a\lfloor x_a\rfloor b_a\Bigr)
    =\sum_a m_a f(\{x_a\})\le0 .
\]
Since $m_a>0$ and $f<0$ on $(0,1)$, each $x_a$ is an integer.
The same reduction gives every $t\in L$ a lift with bounded
box coordinates. Thus each bounded subset of $W^\perp$ meets $L$ in
only finitely many points, and $L$ spans $W^\perp$ since $\Lambda$
spans $\RR^r$. Two lifts differ by an element of $\Lambda\cap W$,
so the residues are well defined and the integer parts can vary
independently. Adding lifts proves additivity, giving~\eqref{eq:congruences}.
Conversely, lift a lattice basis of $L$ using~\eqref{eq:congruences}.
These lifts together with the $b_a$ form a real basis. Subtracting
integer combinations of the lifts reduces every solution to one
with $t=0$, hence to an integer combination of the $b_a$.

On the residue class $s$ modulo $1$, the minimum of
$f(x)=(x-\tfrac12)^2-\tfrac14$ is $-h(s)$. It is attained exactly
at the representatives in $[0,1]$, with two choices when $s=0$.
Since $m_a>0$, minimising each term $m_a f(x_a)$ independently
in~\eqref{eq:sphere} gives the first minimum. Only $-g(t)$ changes
sign under $t\mapsto-t$, which gives the second.

For positive definite $K$, use the metric with squared norm
$K[t]+\sum_a m_a x_a^2$. Completing the square gives
$F(z)=\|z-c\|^2-\|c\|^2$, where $c$ is uniquely determined by
\[
 c-\pi c=\tfrac12\sum_a b_a,\qquad
 2K(\pi c,t)=g(t)\quad(t\in W^\perp).
\]
The even function $\Delta$
has only finitely many zeros on $L$, since $h$ is bounded and
$g$ is linear.
If $\Delta\ge0$, the minimum at $t$ vanishes precisely when
$t\in T$ and $g(t)\ge0$. This gives~\eqref{eq:fibres} and the
coordinate choices in each fibre.
Since $0\in V$, the group $\Span_{\ZZ}(V-V)$ projects onto
$\Span_{\ZZ}T$ and contains the kernel, generated by the $b_a$.
This proves~\eqref{eq:generation}.
\end{proof}

\subsection*{Equations on the vertices}
The box also simplifies the equations for the perfection rank.
Every polynomial of degree at most two vanishing on its corners
has a unique expression
\begin{equation}\label{eq:polynomial}
 Q[t]+\sum_a \beta_a f(x_a)+\sum_a(2x_a-1)\ell_a(t)+\ell_0(t),
\end{equation}
where $\beta_a\in\RR$, $Q$ is a quadratic form on $W^\perp$ and
$\ell_0,\ell_1,\ldots,\ell_q$ are arbitrary linear forms on $W^\perp$.
Evaluation at $0$ removes the constant term. Evaluation at $b_a$
makes the coefficients of $x_a$ and $x_a^2$ opposite, and
evaluation at $b_a+b_{a'}$ for $a\ne a'$ removes $x_a x_{a'}$.
The mixed terms determine the $\ell_a$ uniquely, leaving only
terms in $t$. Centring at $x_a=\tfrac12$ makes each
$(2x_a-1)\ell_a(t)$ invariant under $(x,t)\mapsto(\mathbf1-x,-t)$.

To obtain a lower bound on $\rho$, first set
$\ell_0=\cdots=\ell_q=0$ in~\eqref{eq:polynomial}. We count the
independent equations on $Q$ and the $\beta_a$. In any real basis
of $W^\perp$ write
\[
 E(t)=\bigl((t_it_j)_{1\le i\le j\le d},h(p_1(t)),\ldots,h(p_q(t))\bigr)
 \qquad(t\in L).
\]
A change of basis acts invertibly on the entries $t_i t_j$, so the
rank of any collection of rows is independent of the basis.
Since $h$ is even, $E(-t)=E(t)$.
For a finite set $S=-S\subseteq L$, let $E_S$ be the matrix with one
row $E(t)$ for each pair $\{t,-t\}$ in $S\setminus\{0\}$.
In sums of rows we allow repetitions and put $E(0)=0$.

To describe the constraints on the linear forms, put
\begin{equation}\label{eq:spaces}
 U_a=\Span_{\RR}(T\cap\ker p_a),\qquad
 U_g=\Span_{\RR}(T\cap\ker g).
\end{equation}

\Needspace{11\baselineskip}
\begin{lemma}[Rank from the fibres]\label{lem:rank}
For any box in $P$,
\begin{equation}\label{eq:evaluation}
 \rho\ge q+\binom{d+1}{2}+\varepsilon-\rank E_T.
\end{equation}
If $E_T$ has full row rank, we can refine~\eqref{eq:evaluation} to
\begin{equation}\label{eq:exact}
 \rho-\left(q+\binom{d+1}{2}+\varepsilon-\rank E_T\right)
 =\sum_a\operatorname{codim}_{W^\perp} U_a
     +\operatorname{codim}_{\ker g} U_g.
\end{equation}
\end{lemma}

\begin{proof}
Consider the space of polynomials of degree at most two that
vanish on $V$. Map each polynomial to its tuple of linear forms
$(\ell_1,\ldots,\ell_q,\ell_0)$ in~\eqref{eq:polynomial}.
For $(x,t)\in V$, Lemma~\ref{lem:fibres} gives
$f(x_a)=-h(p_a(t))$. Thus the polynomial vanishes there precisely when
\[
 Q[t]-\sum_a\beta_a h(p_a(t))
 =-\ell_0(t)-\sum_a(2x_a-1)\ell_a(t).
\]
In the kernel the right-hand side is zero. With the coefficients of
$t_i t_j$ in $Q[t]$ and the numbers $-\beta_a$ as unknowns,
the coefficient matrix reduces to $E_T$ on deleting zero and
repeated rows by~\eqref{eq:fibres}. Thus the kernel has dimension
$q+\binom{d+1}2-\rank E_T$. Since $-F$ maps to $(0,\ldots,0,g)$,
the image has dimension at least $\varepsilon$.
Rank--nullity gives~\eqref{eq:evaluation}.

For fixed $t\in\pi V$ we may switch $x_a$ from $0$ to $1$ exactly
when $p_a(t)=0$. This changes the right-hand side by $-2\ell_a(t)$.
By~\eqref{eq:fibres} the right-hand side is independent of $x$
in every fibre precisely when $\ell_a|_{U_a}=0$ for all $a$.
Both $t$ and $-t$ occur in $\pi V$ exactly when $t\in T\cap\ker g$.
Then $(x,t)\mapsto(\mathbf1-x,-t)$ pairs the fibres, and only
$-\ell_0(t)$ changes sign. Thus the equations agree precisely when
$\ell_0|_{U_g}=0$.

Under these restrictions the equation at $t=0$ is automatic.
Choosing one representative in $\pi V$ of each nonzero pair in $T$
leaves one equation in $Q$ and the $\beta_a$ per row of $E_T$.
Full row rank makes the system soluble for every such tuple.
The dimension of the image is then
$\sum_a(d-\dim U_a)+d-\dim U_g$. Since
$d-\dim U_g=\varepsilon+\operatorname{codim}_{\ker g}U_g$,
we obtain~\eqref{eq:exact}.
\end{proof}

For example, take the lattice in $\RR^2$ generated by $b_1=(1,0)$
and $(\tfrac12,1)$. Choose the segment from $0$ to $b_1$ and take
$c=(\tfrac12,\tfrac38)$. Then $L=\ZZ$, $K[t]=t^2$,
$g(t)=3t/4$ and $p_1(t)=t/2\bmod 1$. Thus
$\Delta(t)=t^2-3|t|/4-h(t/2)$ vanishes at $0,\pm1$ and is positive
for $|t|\ge2$, since $h\le1/4$. Although $-1\in T$, the minimum
of $F$ above $-1$ is $3/2$. Hence $\pi V=\{0,1\}$ and the vertices
are $0$ and the two generators. The single row $(1,1/4)$ of $E_T$
gives $\rho\ge2$ by~\eqref{eq:evaluation}. Since $U_1=\{0\}$ and
$U_g=\ker g=\{0\}$, \eqref{eq:exact} gives $\rho=3$.
The extra term $(2x_1-1)t$ vanishes on the base because $t=0$
and at the third vertex because $x_1=1/2$.

\Needspace{9\baselineskip}
\subsection*{The bound in codimensions zero to three}
In these codimensions we look for independent equations of the
form $f(\ell)=0$ with $\ell$ in the dual lattice $\Lambda^\vee$
of linear forms taking integer values on $\Lambda$.
We use $L^\vee$ in the same sense.

\begin{proposition}[Small codimension]\label{prop:small}
For $0\le d\le3$,
\[
 \Span_{\RR}\{\ell\in\Lambda^\vee\mid\ell(V)\subseteq\{0,1\}\}
 =(\RR^r)^*.
\]
In particular one can choose $r$ such forms $\ell$ for which the polynomials
$f(\ell)$ are linearly independent and vanish on $V$.
\end{proposition}

\begin{proof}
The last assertion follows from the first by comparing the linear
parts $-\ell$. For $d=0$ take the $x_a$ themselves. Suppose now that
$1\le d\le3$ and that the indicated forms fail to span. Choose a
nonzero vector $z_0$ in their common kernel. We shall use $z_0$ to
construct a linear functional $\varphi$ on polynomials of degree at
most two such that
\[
 \varphi(F)<0,\qquad
 \varphi(f(\ell))\ge0\quad\text{for every }\ell\in\Lambda^\vee,
\]
and then use the empty sphere to show that these inequalities are
incompatible.

Since $V$ spans $\RR^r$, write $z_0=\sum_{v\in V} a_v v$.
Rescale $z_0$ and the coefficients so that
$\sum_v a_v^2<1/(|V|+2)$. For every nonzero real linear form
$\ell$, Cauchy--Schwarz gives
\[
 \ell(z_0)^2\le\Bigl(\sum_v a_v^2\Bigr)\sum_v\ell(v)^2
              <\frac{1}{|V|+2}\sum_v\ell(v)^2.
\]
Put
\[
             \varphi(J)=\sum_{v\in V}J(v)-J_2(z_0),
\]
where $J_2$ is the homogeneous quadratic part of $J$.
Then $\varphi(F)=-\|z_0\|^2$. For $\ell\in\Lambda^\vee$ the sum
$R=\sum_{v\in V}f(\ell(v))$ is a nonnegative integer. If $R=0$,
every $\ell(v)$ is $0$ or $1$, so $\ell(z_0)=0$. If $R\ge1$,
the inequality $n^2\le2f(n)+1$ gives
\[
 (|V|+2)\ell(z_0)^2<\sum_{v\in V}\ell(v)^2\le2R+|V|\le(2+|V|)R .
\]
In either case $\varphi(f(\ell))=R-\ell(z_0)^2\ge0$.

We shall bound $\varphi(F)$ from below by a nonnegative linear
combination of the values $\Delta(u)$, $u\in L$. To find the
weights, consider the quadratic form on $(W^\perp)^*$ given by
\[
 \mathcal Q[\alpha]=\varphi\bigl((\alpha\circ\pi)^2\bigr)
     =\sum_{v\in V}\alpha(\pi v)^2-\alpha(\pi z_0)^2.
\]
The Cauchy--Schwarz estimate above with $\ell=\alpha\circ\pi$
gives $\mathcal Q[\alpha]>0$ for $\alpha\ne0$.

The only step requiring $d\le3$ is to find an \emph{obtuse superbase}
of $L^\vee$ for $\mathcal Q$ (see Conway and Sloane
\cite[p.~57, \S6 and Theorem~8]{CS92}). A superbase consists of vectors
$c_0,\ldots,c_d$ summing to zero, any $d$ of which form a lattice
basis. It is obtuse if $\mathcal Q(c_i,c_j)\le0$
for $i\ne j$. Adjoining the negative sum to a basis gives a
superbase. Choose one minimising $\sum_i\mathcal Q[c_i]$.
A minimum exists since $\{u\in L^\vee\mid\mathcal Q[u]\le M\}$
is finite for every $M$.
Suppose $\mathcal Q(c_0,c_1)>0$ after relabelling.
Then $d=2$ or $3$, since $c_1=-c_0$ for $d=1$.
With $\gamma=2/(d-1)$, make the replacements
\[
 c_0\mapsto -c_0,\quad c_1\mapsto c_1,\quad
 c_i\mapsto c_i+\gamma c_0\quad(2\le i\le d).
\]
The first $d$ vectors still form a lattice basis, since the
change is integral and is its own inverse. The sum stays zero
because $(d-1)\gamma=2$.

The sum of squared lengths changes by
\[
 \begin{aligned}
 \sum_{i=2}^d\bigl(\mathcal Q[c_i+\gamma c_0]-\mathcal Q[c_i]\bigr)
 &=2\gamma\mathcal Q\Bigl(c_0,c_0+\sum_{i=2}^d c_i\Bigr)\\
 &=-2\gamma\mathcal Q(c_0,c_1)<0,
 \end{aligned}
\]
contrary to minimality.

Let $u_1,\ldots,u_d$ be the basis of $L$ dual to $c_1,\ldots,c_d$
and put $u_0=0$. Write $s_i=\alpha(u_i)$, so
$\alpha=\sum_{i=0}^d s_i c_i$. For $0\le i<j\le d$ put
$u_{ij}=u_i-u_j$ and $\kappa_{ij}=-\mathcal Q(c_i,c_j)
\ge0$. Since $\sum_i c_i=0$, we have
$\mathcal Q[c_i]=-\sum_{j\ne i}\mathcal Q(c_i,c_j)$. Hence
\[
 \mathcal Q[\alpha]=\sum_{i<j}\kappa_{ij}(s_i-s_j)^2
                  =\sum_{i<j}\kappa_{ij}\alpha(u_{ij})^2.
\]
Squares of linear forms span the quadratic forms, so
$\varphi(K[\pi z])=\sum_{i<j}\kappa_{ij}K[u_{ij}]$.

The difficulty with the other terms of $F$ is that $x_a$ need not
take integer values on $\Lambda$. We shall correct the fractional
part by rounding a linear form on $W^\perp$. To recover the same
weights $\kappa_{ij}$ we need to round all the differences
$s_i-s_j$ at once.
Take $\theta$ uniform on $[0,1)$ and put
\[
 \alpha_\theta=\sum_{i=0}^d\lfloor s_i+\theta\rfloor c_i\in L^\vee.
\]
Since $s_0=0$, the coefficient of $c_0$ stays zero. Using the
same $\theta$ for all coefficients gives
\[
 \alpha_\theta(u_{ij})=\lfloor s_i+\theta\rfloor-\lfloor s_j+\theta\rfloor
       =\lfloor s_i-s_j+\{s_j+\theta\}\rfloor .
\]
As $\{s_j+\theta\}$ is uniform on $[0,1)$, the difference rounds
up from its floor with probability $\{s_i-s_j\}$. Hence
\[
 \mathbb E\,\alpha_\theta(u_{ij})=s_i-s_j,\qquad
 \mathbb E\!\left[(\alpha_\theta(u_{ij})-(s_i-s_j))^2\right]=h(s_i-s_j).
\]
Taking $i=0$ gives $\mathbb E\alpha_\theta=\alpha$ since $u_{0j}=-u_j$.

For any real linear form $\ell$ on $\RR^r$ with
$\ell-\alpha\circ\pi\in\Lambda^\vee$ we have
$\ell+(\alpha_\theta-\alpha)\circ\pi\in\Lambda^\vee$.
Since $\mathbb E\alpha_\theta=\alpha$, the identity
$f(y+s)=f(y)+(2y-1)s+s^2$ gives
\begin{equation}\label{eq:rounding}
 \begin{aligned}
 0\le \mathbb E\varphi\bigl(f(\ell+(\alpha_\theta-\alpha)\circ\pi)\bigr)
    &=\varphi(f(\ell))+\mathbb E\mathcal Q[\alpha_\theta-\alpha]\\
    &=\varphi(f(\ell))+\sum_{i<j}\kappa_{ij}h(\alpha(u_{ij})).
 \end{aligned}
\end{equation}

For $\ell=x_a$ take $\alpha=\sum_{i=1}^d\{p_a(u_i)\}c_i$.
Then $\alpha\bmod 1=p_a$ on $L$, so $x_a-\alpha\circ\pi\in\Lambda^\vee$
by~\eqref{eq:congruences}. Thus~\eqref{eq:rounding} gives
\[
 \varphi(f(x_a))\ge-\sum_{i<j}\kappa_{ij}h(p_a(u_{ij})).
\]
To bound the linear term, take $\ell=\alpha\circ\pi$
in~\eqref{eq:rounding}, first with $|\alpha(u_{ij})|\le1$ for all $i<j$.
By~\eqref{eq:unit} and the expansion of $\mathcal Q$,
\[
 \begin{aligned}
 \varphi(\alpha\circ\pi)
 &\le\mathcal Q[\alpha]+\sum_{i<j}\kappa_{ij}
       \bigl(|\alpha(u_{ij})|-\alpha(u_{ij})^2\bigr)\\
 &=\sum_{i<j}\kappa_{ij}|\alpha(u_{ij})|.
 \end{aligned}
\]
The two outer expressions are positively homogeneous in $\alpha$.
A sufficiently small positive multiple of $g$ satisfies all the
restrictions, so the bound holds for $\alpha=g$.

Combining these estimates in~\eqref{eq:sphere} and using
Lemma~\ref{lem:fibres}, we obtain
\[
 \varphi(F)=\varphi(K[\pi z])-\varphi(g\circ\pi)
    +\sum_a m_a\varphi(f(x_a))
 \ge\sum_{i<j}\kappa_{ij}\Delta(u_{ij})\ge0.
\]
This contradicts $\varphi(F)<0$.
\end{proof}

This proves~\eqref{eq:rank} for $d\le3$. The unit cube is Delaunay
in $\ZZ^r$ with $F=\sum_{a=1}^r f(x_a)$. Taking the whole cube as
the box in~\eqref{eq:polynomial} leaves just the $r$ terms
$\beta_a f(x_a)$, so \mbox{$\rho=r$}. Any $q$ coordinate edges
at $0$ now give equality for $d=r-q\le3$.

\section{Reflection and counting modulo two}\label{sec:binary}

For $d\ge4$ we shall bound the rank of $E_T$ by selecting a
basis of rows whose representatives in $L$ lie in distinct
nonzero classes modulo $2L$. The key restriction on these classes
comes from a reflection.

Let $b$ be the centroid of four possibly repeated points
$z_0,\ldots,z_3$ in a real vector space. For every polynomial $J$
of degree at most two,
\begin{equation}\label{eq:four}
 \sum_{i=0}^3 J(2b-z_i)=\sum_{i=0}^3 J(z_i)
\end{equation}
because $J(b+y)-J(b-y)$ is linear in $y$ and the $z_i-b$ sum to zero.

For $u_1,u_2,u_3\in L$ with $u_1+u_2+u_3\in2L$, reflection in
the centroid of $0,u_1,u_2,u_3$ preserves $L$. We shall compare
$\Delta$ before and after reflection by lifting the points to
$\Lambda$. The comparison will also apply in
Section~\ref{sec:equality}, before we know that $K$ is positive definite.

\begin{lemma}[A half-sum inequality]\label{lem:tight}
Let $L$ be any lattice, $K$ a quadratic form and $g$ a linear
form on its real span. For homomorphisms $p_a\colon L\to\RR/\ZZ$
and weights $m_a>0$, define $\Delta$ by~\eqref{eq:tight}.
If $u_1,u_2,u_3\in L$ have sum in $2L$, put $w_0=(u_1+u_2+u_3)/2$
and $w_i=w_0-u_i$ for $1\le i\le3$. We have
\begin{equation}\label{eq:inequality}
 \sum_{i=0}^3\Delta(w_i)\le\sum_{i=1}^3\Delta(u_i).
\end{equation}
Equality in~\eqref{eq:inequality} implies
\begin{equation}\label{eq:halfsum}
 \sum_{i=0}^3 E(w_i)=\sum_{i=1}^3 E(u_i).
\end{equation}
\end{lemma}

\begin{proof}
The four $w_i$ represent the eight signed half-sums
$(\pm u_1\pm u_2\pm u_3)/2$ up to overall sign, with multiplicities.
Changing the sign of one $u_i$ thus permutes the $w_i$ up to
sign. For example, replacing $u_1$ by $-u_1$ gives
$w_1,w_0,-w_3,-w_2$. Since $\Delta$ and $E$ are even, we may
choose the signs of the $u_i$ so that $g(u_i)\ge0$.

In $\RR^q\oplus\Span_{\RR}L$ take the $b_a$ to be the coordinate
vectors of the first summand and $\pi$ the projection onto the second.
Use~\eqref{eq:congruences} to construct $\Lambda$ from $L$ and the
$p_a$, and define $F$ by the last expression in~\eqref{eq:sphere}.
For $i=1,2,3$ choose $z_i\in\Lambda$ with $\pi z_i=u_i$
minimising $F$ on its fibre. Then $F(z_i)=\Delta(u_i)$.
To make the reflections lattice points, choose a lift $v\in\Lambda$
of $w_0$ and take the box corner $z_0$ given by
\[
 z_1+z_2+z_3-2v=\sum_a n_a b_a\quad(n_a\in\ZZ),\qquad
 z_0=\sum_{a:\,n_a\text{ odd}}b_a .
\]
Then $\sum_{i=0}^3 z_i\in2\Lambda$ and $F(z_0)=0$.

The reflections $z'_i=\tfrac12\sum_{j=0}^3z_j-z_i$ belong to
$\Lambda$ and project to $w_i$. By Lemma~\ref{lem:fibres}
and~\eqref{eq:four},
\[
 \sum_{i=0}^3\Delta(w_i)\le\sum_{i=0}^3F(z'_i)
     =\sum_{i=0}^3F(z_i)=\sum_{i=1}^3\Delta(u_i).
\]
Since $\Delta(w_i)\le\min_{\pi z=w_i,\,z\in\Lambda}F(z)\le F(z'_i)$,
equality forces each $z'_i$ to minimise $F$ on its fibre.
As all $m_a$ are positive, every one of the eight points
satisfies $f(x_a)=-h(p_a(t))$ for each $a$. Applying~\eqref{eq:four}
to $f(x_a)$ and to each $t_jt_k$ now gives~\eqref{eq:halfsum}.
\end{proof}

\subsection*{Choosing representatives modulo two}
For the projected lattice of $P$, set $G=L/2L\simeq\FF_2^d$.
Each one-dimensional subspace of $G$ has just one nonzero vector,
so we identify the points of its projective space with $G\setminus\{0\}$.
A \emph{projective line} consists of the three nonzero vectors $b,b',b+b'$
of a two-dimensional subspace. A \emph{circuit} is a minimally
linearly dependent set over $\FF_2$. Its elements sum to zero,
and no nonempty proper subset has sum zero.
Here a \emph{lift} of $b\in G$ is a vector $u_b\in L$ with $u_b+2L=b$.
The row $E(t)$ may vary within a single class modulo $2L$,
so we must choose the lifts with care.

\begin{lemma}[Selection of rows]\label{lem:selection}
One can choose a basis of the row space of $E_T$ of the form
$\{E(u_b)\mid b\in B\}$, where $B\subseteq G\setminus\{0\}$ and
the lifts $u_b\in T$ satisfy
\begin{equation}\label{eq:lines}
   b,b',b+b'\in B\quad\Longrightarrow\quad
   \pm u_b\pm u_{b'}\pm u_{b+b'}=0
\end{equation}
for some choice of signs on each line.
\end{lemma}
\begin{proof}
We seek a linear functional $\alpha$ on the row space with
$\alpha(E(t))\ge1$ for $t\in T\setminus\{0\}$ and equality on a
basis. Applying $\alpha$ to~\eqref{eq:halfsum} will force one
of the $w_i$ to vanish when the three rows on the right belong
to this basis.

Since $K$ is positive definite and $T$ is finite, a sufficiently
large multiple of $E(t)\mapsto K[t]$ satisfies the inequalities.
Start with such an $\alpha$. If the rows giving equality do not span
the row space, choose a linear functional $\beta$ vanishing on them
and negative on some other row. Replace $\alpha$ by
$\alpha+\lambda\beta$, where
\[
 \lambda=\min_{\substack{t\in T\\ \beta(E(t))<0}}
          \frac{\alpha(E(t))-1}{-\beta(E(t))}>0 .
\]
The minimum is over a nonempty finite set with positive numerators.
This choice preserves all inequalities and all previous equalities.
The span of the rows giving equality grows at each step, since
$\beta$ vanishes on the old span and is negative on each minimising row.
Iterating, we obtain the desired $\alpha$ and basis.

Take $k$ distinct basis rows, $1\le k\le3$, whose representatives
sum to a vector in $2L$. Pad the list of representatives with zeros
to obtain $u_1,u_2,u_3$. By~\eqref{eq:inequality},
\[
 0\le\sum_{i=0}^3\Delta(w_i)\le\sum_{j=1}^3\Delta(u_j)=0 .
\]
Thus each $w_i$ lies in $T$ and equality gives~\eqref{eq:halfsum}.
Applying $\alpha$ to that equation gives
$\sum_i\alpha(E(w_i))=k<4$. Hence some $w_i$ vanishes, so the
$k$ representatives sum to zero for some choice of signs.
For $k=1$ this would give the zero row, and for $k=2$ it would
give two identical rows. Thus the classes are nonzero and distinct.
For $k=3$ the conclusion is precisely~\eqref{eq:lines}.
\end{proof}

\subsection*{The number of classes}
Let $M_d=d+2^{d-1}$, the number of opposite pairs in $\mathcal C$.
The bound on $|B|$ in the following proposition suffices for
the rank estimate. At equality we shall also need to know how
the classes in $B$ are distributed.

\begin{proposition}[Number of classes]\label{prop:binary}
Suppose $d\ge4$ and $B\subseteq G\setminus\{0\}$ admits fixed
lifts satisfying~\eqref{eq:lines}. Then $|B|\le M_d$. If equality
holds, there is a codimension-one subspace $H$ of $G$ and a circuit
$\{\xi_1,\ldots,\xi_d\}$ spanning $H$ such that
\begin{equation}\label{eq:split}
 B=(G\setminus H)\sqcup\{\xi_1,\ldots,\xi_d\}.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:rank} for $d\ge4$]
Take the row basis indexed by $B$ in Lemma~\ref{lem:selection}.
Combining Lemma~\ref{lem:rank} with Proposition~\ref{prop:binary}
gives
\begin{equation}\label{eq:chain}
 q+\binom{d+1}2+\varepsilon-\rho\ \le\ \rank E_T=|B|\ \le\ M_d .
\end{equation}
Since $M_d-\binom{d+1}2=H_d$, we obtain
$\rho\ge q-H_d+\varepsilon$. The sphere equation also gives
$\rho\ge1$, proving~\eqref{eq:rank} in this range.
\end{proof}

\subsection*{Two paths modulo two}
To prove Proposition~\ref{prop:binary} we follow two paths whose
steps lie in a circuit. We shall use the same paths to recover
the lattice at equality. We write $\langle\,\cdot\,\rangle$ for
the span of classes over $\FF_2$.

Lifts of classes independent over $\FF_2$ are independent over
$\RR$. Indeed, writing the lifts as columns in a lattice
basis, we can select as many rows as there are columns to obtain
a square matrix with odd determinant. Thus the lifts of a circuit
admit at most one real linear relation up to scale.

\begin{lemma}[Two paths related by translation]\label{lem:paths}
Let $L$ be a lattice and $S\subseteq L/2L$. Fix a lift $u_b$ for
each $b\in S$, with $u_0=0$ if $0\in S$. Let $j_1,\ldots,j_k$ form
a circuit in $S$, with $k\ge3$, and put $U=\langle j_1,\ldots,j_k\rangle$.
Suppose that whenever $b,b+j_i\in S$, the lifts of $b,b+j_i,j_i$
sum to zero for some choice of signs, as in~\eqref{eq:lines}.
Since $\sum_i j_i=0$, the half-sum $v=\tfrac12\sum_{i=1}^k u_{j_i}$
lies in $L$. Put $A=(v+2L)+U$ in $L/2L$.

A walk in $S$ takes steps among the $j_i$ and may revisit vertices.
Along such a walk keep the lifts fixed but allow their signs to vary
from one visit to the next. The signs can be chosen so that each
step $j_i$ gives a displacement $\pm u_{j_i}$. If the walk
starts and ends at $z$ and its steps are a permutation of
$j_1,\ldots,j_k$, then either $z\in A$ or the $u_{j_i}$ sum to
zero for some choice of signs.

Starting at $z$ and $z+j_1$, successively add $j_2,\ldots,j_k$
to each. If both paths stay in $S$, then
\[
 2u_z=\pm u_{j_1}\pm\cdots\pm u_{j_k}.
\]
In particular, all such $z$ lie in $A$, and every coset $D\ne A$
of $U$ satisfies
\begin{equation}\label{eq:omissions}
             |D\setminus S|\ \ge\ \frac{2^{k-1}}{2(k-1)} .
\end{equation}
\end{lemma}

For instance, when $k=4$ the two paths exchange endpoints in
three steps. The vertical edges all have direction $j_1$.
\[
\begin{array}{ccccccc}
 z & \xrightarrow{\ j_2\ } & z+j_2 & \xrightarrow{\ j_3\ }
   & z+j_2+j_3 & \xrightarrow{\ j_4\ } & z+j_1\\
 \updownarrow && \updownarrow && \updownarrow && \updownarrow\\
 z+j_1 & \xrightarrow{\ j_2\ } & z+j_1+j_2 & \xrightarrow{\ j_3\ }
   & z+j_4 & \xrightarrow{\ j_4\ } & z
\end{array}
\]
A single closed walk may return to either $u_z$ or $-u_z$.
When the two paths avoid $0$, we can keep the difference between
corresponding lifts constant. Exchanging endpoints will then
force a change of sign.

\begin{proof}
For $\sigma_i\in\{\pm1\}$ we have
$\tfrac12\sum_i\sigma_i u_{j_i}-v=-\sum_{i:\,\sigma_i=-1}u_{j_i}$,
so every signed half-sum has class in $A$.
In particular, a choice with sum zero gives $A=U$.

Along a walk, start with $u_z$ and at each visit choose the sign
of the next lift so that the displacement is $\pm u_{j_i}$ for
a step in direction $j_i$. This is possible by hypothesis.
On a closed walk using each direction once we return to $u_z$
or $-u_z$. The first case gives a signed sum of zero and the
second gives $2u_z=\sum_i\pm u_{j_i}$, proving the first assertion.

For the two paths in the statement, each joins $z$ to $z+j_1$
in one order or the other, since $j_2+\cdots+j_k=j_1$. If either
path visits $0$, traverse it from $z$ and close it by the step
$j_1$. We can ensure that we end at $-u_z$ by changing all signs
after the visit to $0$ if necessary. Hence assume neither path
visits $0$.

Choose $\delta=\pm u_{j_1}$ so that $u_z+\delta=\pm u_{z+j_1}$.
Take $u_z,u_z+\delta$ as the initial lifts. We shall keep the
difference between the second and first lifts equal to $\delta$.

Suppose the current lifts are $p,p+\delta$. By~\eqref{eq:lines}
we can choose the next two to be
\[
 p+\sigma u_{j_i},\qquad p+\delta+\tau u_{j_i},
 \qquad \sigma,\tau\in\{\pm1\}.
\]
The four corner classes form the coset
$(p+2L)+\langle j_1,j_i\rangle$, which avoids $0$. Thus
$p,u_{j_1},u_{j_i}$ are independent over $\RR$.
In the sum of the new lifts the coefficient of $p$ is $2$.
Thus the relation on the edge joining them must use their
difference, so $\delta+(\tau-\sigma)u_{j_i}=\pm u_{j_1}$.
Independence gives $\tau=\sigma$, as required.

The paths exchange endpoints, so the final lifts are
$\pm(u_z+\delta),\pm u_z$. The initial lifts are independent
since their classes are distinct and nonzero. The only final pair
with difference $\delta$ is therefore $(-u_z-\delta,-u_z)$.
The displacement along the first path gives
\[
 \sum_{i=2}^k\pm u_{j_i}=(-u_z-\delta)-u_z=-2u_z-\delta,
\]
which gives the asserted formula for $2u_z$ and puts $z$ in $A$.

Write $z+P_0$ for the set of vertices visited by the two paths.
The offsets $P_0\subseteq U$ depend only on the order of the circuit.
Each path has $k$ vertices and the two share their endpoints, so
$|P_0|\le2(k-1)$. For $z$ in a coset $D\ne A$, both paths stay
in $D$ and at least one must leave $S$. Thus
$D\subseteq\bigcup_{t\in P_0}((D\setminus S)-t)$, giving
\[
 2^{k-1}=|D|\le |P_0|\,|D\setminus S|\le 2(k-1)|D\setminus S| .
\]
This proves~\eqref{eq:omissions}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:binary}]
Suppose $B$ contains a line with span $U$. Apply
Lemma~\ref{lem:paths} with $S=B$ and $k=3$. By~\eqref{eq:lines}
the lifts on the line sum to zero up to signs, so every coset
other than $U$ contains at least one point outside $B$.
In particular, $B$ cannot contain all seven nonzero points of a
three-dimensional subspace.

\smallskip
\noindent\emph{Counting in a quotient.}
Put $n=d-1$, $N=2^n$ and $e=|B|-N$. We need only consider $e\ge d$.
For $y\in B$ write $N_B(y)=B\cap(y+B)$ for its set of neighbours.
Each line through $y$ contained in $B$ contributes two neighbours.
Choose $x\in B$ with $|N_B(x)|=\min_{y\in B}|N_B(y)|$.
We shall use minimality only for circuits of length four.
To count the excess $e$, pair points of $G$ that differ by $x$.
For $\pi_x\colon G\to G_x=G/\langle x\rangle$ put
\[
 \mathcal D_i=\{z\in G_x\mid |\pi_x^{-1}(z)\cap B|=i\}
 \quad (i=0,1,2),\qquad m=|\mathcal D_2|.
\]
We shall show that $\mathcal D_2$ is a circuit of size $d$ and
$\mathcal D_0$ is empty. We can then follow the lifts throughout
the quotient.

We have $N_B(x)=\pi_x^{-1}(\mathcal D_2)$, so $|N_B(x)|=2m$.
Over $0$ only $x$ belongs to $B$. Since
$|B|=|\mathcal D_1|+2m$ and $N=|\mathcal D_0|+|\mathcal D_1|+m$,
we have $e=m-|\mathcal D_0|$. Moreover, $\mathcal D_2$ contains no line,
since the three pairs over a line together with $x$ would give
the seven points excluded above.

Passing from $G$ to $G_x$ identifies $b$ and $b+x$. To make their
lifts agree up to sign whenever both points belong to $B$, we
project $L$ along $u_x$. Let $L_x$ be its image in
$W^\perp/\RR u_x$. The greatest common divisor
of the coordinates of $u_x$ in a lattice basis is odd, since
$x\ne0$. Dividing by it gives a primitive vector of class $x$.
By the Euclidean algorithm, integer row operations take its
coordinate column to the first coordinate vector. Thus it extends
to a basis of $L$. The remaining basis vectors project to a basis
of $L_x$, giving a natural identification $L_x/2L_x\simeq G_x$.
Put $S=G_x\setminus\mathcal D_0$. For each $z\in S$, choose
$b\in B$ with $\pi_x(b)=z$. The image $w_z$ of $u_b$ in $L_x$
is a lift of $z$ under $L_x\to L_x/2L_x\simeq G_x$.
In particular $w_0=0$. If $z\in\mathcal D_2$, the relation on the line
$b,b+x,x$ shows that either choice gives the same image up to sign.
The lifts satisfy
\begin{equation}\label{eq:steps}
 w_{z+j}=\pm w_z\pm w_j
 \qquad (j\in\mathcal D_2,\ z,z+j\in S).
\end{equation}
To see this, choose a point of $B$ over each endpoint. Their
sum lies over $j$ and hence belongs to $B$, so~\eqref{eq:lines}
gives~\eqref{eq:steps}. We can therefore use Lemma~\ref{lem:paths}
in $S$ with lifts $w_z$ for any circuit in $\mathcal D_2$.

We show that any $n$ points of $\mathcal D_2$ form a basis of $G_x$.
Suppose instead that a shortest circuit $C$ in $\mathcal D_2$ has
length $k\le n$. Since $\mathcal D_2$ contains neither $0$ nor a
line, $k\ge4$. Let $U=\langle C\rangle$ and let $A$ be the coset
defined by the lifts of $C$ in Lemma~\ref{lem:paths}.
By~\eqref{eq:omissions} each coset $D\ne A$ of $U$ contains at least
two points of $\mathcal D_0$, since $2^{k-1}>2(k-1)$.
It suffices to show that $\mathcal D_2\cap U=C$ and that each coset
$D\ne U$ contains at most two points of $\mathcal D_2$.
Indeed, omitting $U$ in the first sum and $A$ in the second leaves
$N/2^{k-1}-1$ cosets in each, so these estimates would give
\[
 \begin{aligned}
 |\mathcal D_2|-k
 &=\sum_{D\ne U}|D\cap\mathcal D_2|
   \le 2\bigl(N/2^{k-1}-1\bigr)\\
 &\le\sum_{D\ne A}|D\cap\mathcal D_0|
   \le|\mathcal D_0|.
 \end{aligned}
\]
This would imply $e\le k<d$, a contradiction.

For $k\ge5$, every element of $U$ is a sum of at most
$\lfloor k/2\rfloor$ elements of $C$, by replacing a subset with
its complement if necessary. An extra point of $\mathcal D_2$ in
$U$, or two of its points in the same coset outside $U$, would
therefore give a dependent set of size at most
$2+\lfloor k/2\rfloor<k$. Only $k=4$ remains.

\smallskip
\noindent\emph{Four directions.}
Here $4\le n$, so $d\ge5$. Let $C=\{i_1,i_2,i_3,i_4\}$ be any
four-element circuit in $\mathcal D_2$. Take $U$ and $A$ for
this circuit as in Lemma~\ref{lem:paths}.
The set $J=\{0,i_1+i_2,i_1+i_3,i_1+i_4\}$ is a two-dimensional
subspace since $\sum_a i_a=0$. Thus $U=J\sqcup C$ and $C=i_1+J$.
Since $\mathcal D_2$ contains no line, $\mathcal D_2\cap U=C$.

It remains to show that each coset of $U$ other than $U$ itself
contains at most two points of $\mathcal D_2$.
We first use the choice of $x$ to
bound the number of pairs disjoint from $B$.

Take $y\in N_B(x)$. Among the $m$ pairs in $N_B(x)$, the point $y$
is adjacent to its partner $y+x$ and at most one point of each
other pair. Indeed, if $y$ were adjacent to both $z$ and $z+x$
in another pair, then $y+z,y+z+x\in B$. Thus
\[
 \pi_x(y),\ \pi_x(z),\ \pi_x(y)+\pi_x(z)\in\mathcal D_2,
\]
a line. Hence $|N_B(x)\cap N_B(y)|\le 1+(m-1)=m$.
Counting also the $N+e-2m$ points of $B$ outside $N_B(x)$
and using the minimality of $|N_B(x)|$ gives
\begin{equation}\label{eq:holes}
  2m=|N_B(x)|\le |N_B(y)|\le m+N+e-2m,\qquad
 |\mathcal D_0|=m-e\le (N-2e)/3 .
\end{equation}

Since $N\ge16$ and $e\ge5$, we have $N/8+2e>9$, whence
$(N-2e)/3<3(N/8-1)$.
By~\eqref{eq:holes}, some coset $D\ne A$ of $U$ contains at most
two points of $\mathcal D_0$, hence at least six points of $S$.
It splits into two cosets of $J$ of size four.
One contains at least two points $p,p'$ of $S$ and the other
at least three. In the latter coset choose $t\in S$ and then
$t'\in S\setminus\{t,t+p+p'\}$. Thus $t+t'\ne p+p'$, and
\[
                    p,\ t,\ p',\ t',\ p
\]
is a closed walk in $S$. Each edge joins the two cosets of $J$,
so its label lies in $C$. Adjacent edges have distinct labels
because the four vertices are distinct. Opposite edges have distinct
labels because $t+t'\ne p+p'$. Thus the walk uses all four
directions. As it lies outside $A$, Lemma~\ref{lem:paths}
gives a choice of signs for which the four lifts sum to zero.

This holds for every four-element circuit in $\mathcal D_2$.
Now fix one such $C$ and choose $v_a=\pm w_{i_a}$ with $\sum_a v_a=0$.
For $j=i_1+i_a$ with $2\le a\le4$ and $p,p+j\in\mathcal D_2\setminus U$,
we claim that $v_1+v_a=\pm w_p\pm w_{p+j}$.
Permuting $2,3,4$, we may take $a=2$, so $j=i_1+i_2=i_3+i_4$.
The pair $p,p+j$ forms a circuit with each of
$\{i_1,i_2\}$ and $\{i_3,i_4\}$. Applying the signed
relation to these two circuits gives
\[
         w_{p+j}=\pm w_p\pm v_1\pm v_2
                =\pm w_p\pm v_3\pm v_4 .
\]
As $p\notin U$, $w_p$ and any three of the $v_a$ are independent.
Thus $w_p$ has the same sign in both expressions. After cancellation
the remaining relation is a multiple of $\sum_a v_a=0$, so
$v_1,v_2$ have the same sign in the first expression, as claimed.

Let $D\ne U$ be a coset of $U$. All points of $D\cap\mathcal D_2$
lie in one coset of $J$, since two in different cosets of $J$
would give a line with a point of $C$. If $Y\subseteq D\cap\mathcal D_2$
and $|Y|=3$, then $(Y+Y)\setminus\{0\}=J\setminus\{0\}$.
Over $\RR$ any three vectors $a,b,c$ have the same span as their
pairwise sums, by $2a=(a+b)+(a+c)-(b+c)$ and cyclic permutation.
Here $v_1+v_4=-(v_2+v_3)$, so the claim gives
\[
 \Span_{\RR}\{w_p\mid p\in Y\}
 \supseteq\Span_{\RR}\{v_1+v_a\mid 2\le a\le4\}
 =\Span_{\RR}\{v_1,v_2,v_3\}.
\]
The right-hand side has dimension three, so the inclusion is an
equality. Yet for each $p\in Y$ we have $p\notin U$, so $w_p$ is
independent of $v_1,v_2,v_3$.

The preceding coset count now gives $e\le4<d$ in the case $k=4$
as well. Thus any $n$ points of $\mathcal D_2$ form a basis of $G_x$.
Since $m\ge e\ge d=n+1$, we can choose a basis in $\mathcal D_2$.
Any remaining point of $\mathcal D_2$ must be the
sum of the entire basis, since a shorter sum would give a circuit
of length at most $n$.
Thus $m=e=d$, $\mathcal D_0=\varnothing$ and $\mathcal D_2$
is a circuit. This proves the bound on $|B|$.

\smallskip
\noindent\emph{Recovering the hyperplane at equality.}
We seek a hyperplane $H$ meeting each pair $\{y,y+x\}$ in
one point, with $x+H\subseteq B$. Over each $z\in\mathcal D_1$,
we must therefore put the point \emph{missing} from $B$ in $H$.
Write $\mathcal D_2=\{c_1,\ldots,c_d\}$.
We now use $S,R$ for subsets of $[d]$ and put
$c_S=\sum_{i\in S}c_i$. The circuit gives the only nonzero
relation over $\FF_2$, so
$c_S=c_R\iff R\in\{S,[d]\setminus S\}$. For $2\le|S|\le d-2$,
$c_S\notin\{0,c_1,\ldots,c_d\}$, so $c_S\in\mathcal D_1$ since
$\mathcal D_0=\varnothing$. Let $z_S$ be the unique point of $B$
over $c_S$.

The point of $H$ over $c_S$ must then be $x+z_S$. Since $\pi_x$
would restrict to an isomorphism on $H$, these prescribed points
must be the values at $c_S$ of a single linear map $G_x\to G$.
We first check additivity for certain pairs of subsets.
Suppose that $S\cap R$, $S\setminus R$, $R\setminus S$ and
$[d]\setminus(S\cup R)$ are all nonempty. Then $S,R$, their
symmetric difference $S\triangle R$ and the three complements
all have size at least two. We claim that
\begin{equation}\label{eq:crossing}
 z_S+z_R+z_{S\triangle R}=x .
\end{equation}
Indeed, start at $0$ and add all $c_i$ in any order.
Since $\mathcal D_0=\varnothing$, \eqref{eq:steps} lets us apply
Lemma~\ref{lem:paths} on all of $G_x$. The walk starts and ends
with lift $w_0=0$,
so its displacements $\pm w_{c_i}$ sum to zero.
Since the $c_i$ form a circuit, the signs in this relation are
unique up to simultaneous reversal, regardless of the ordering.
Write $v_i$ for the resulting signed lifts. For any $I\subseteq[d]$,
putting the indices in $I$ first gives $w_{c_I}=\pm\sum_{i\in I}v_i$.

Since the fourth block is nonempty, $S\cup R\subsetneq[d]$ and
the $v_i$ with $i\in S\cup R$ are independent over $\RR$.
Their sums over the three disjoint nonempty blocks $S\cap R$,
$S\setminus R$ and $R\setminus S$ are therefore independent.
Up to signs, $w_{c_S},w_{c_R},w_{c_{S\triangle R}}$ are the three
pairwise sums of these block sums, hence independent by the identity
used in the four-element case.
Since $c_S+c_R+c_{S\triangle R}=0$, the left side
of~\eqref{eq:crossing} lies in $\ker\pi_x=\{0,x\}$.
If it were $0$, the line relation~\eqref{eq:lines} projected to
the real quotient would contradict this independence.

We now choose $\xi_i$ over $c_i$ so that their subset sums give
the prescribed points. Choose either $\xi_1$ over $c_1$ and set
$\xi_j=x+\xi_1+z_{\{1,j\}}$ for $j\ne1$. Then $\pi_x(\xi_j)=c_j$
and $\xi_j\in B$ since $c_j\in\mathcal D_2$. We show that
\begin{equation}\label{eq:single}
 z_S=x+\sum_{i\in S}\xi_i\qquad(2\le|S|\le d-2).
\end{equation}
For pairs containing $1$ this holds by construction.
For $1<i<j\le d$, \eqref{eq:crossing} gives
\[
 z_{\{i,j\}}=x+z_{\{1,i\}}+z_{\{1,j\}}=x+\xi_i+\xi_j.
\]
This covers all required sizes when $d=4$. For the rest of the
induction suppose $d\ge5$. For $S=\{1,2,3\}$ the two sides
of~\eqref{eq:single} project to $c_S$, so their difference lies
in $\{0,x\}$. If it is $x$, replace every $\xi_i$ by $\xi_i+x$.
This adds $3x=x$ to the triple sum and $2x=0$ to every pair sum.

Whenever the four blocks are nonempty and~\eqref{eq:single}
holds for $S$ and $R$, \eqref{eq:crossing} gives
\[
 z_{S\triangle R}=x+z_S+z_R=x+\sum_{i\in S\triangle R}\xi_i.
\]
For $R=\{i,j\}$ with $i\in S$ and $j\notin S$, the block sizes
are $1,|S|-1,1,d-|S|-1$, all positive for $2\le|S|\le d-2$.
This replaces $i$ by $j$. Such exchanges connect any two subsets
of the same size, so the formula holds for every triple.
For $3\le k\le d-3$, take $|S|=k$, $|R|=3$ and $|S\cap R|=1$.
The block sizes are $1,k-1,2,d-k-2$, all positive. This yields
the formula for a set of size $k+1$, hence by exchanges for
all sets of that size, completing the induction.

As $z_S=z_{[d]\setminus S}$, \eqref{eq:single} gives
$\sum_i\xi_i=0$. Thus $H=\langle\xi_1,\ldots,\xi_d\rangle$
has dimension at most $d-1$. It maps onto $G_x$, so it is a
hyperplane and $\pi_x|_H$ is an isomorphism. In particular
$x\notin H$ and the $\xi_i$ form a circuit. Over $0$ the set $B$
contains only $x$. Over each other index in $\mathcal D_1$ it
contains just the point in $x+H$ by~\eqref{eq:single}, and over
$c_i$ it contains both $\xi_i$ and $x+\xi_i$. This proves~\eqref{eq:split}.
\end{proof}

\Needspace{11\baselineskip}
\section{Geometry of equality}\label{sec:equality}

Under~\eqref{eq:equality} both inequalities in~\eqref{eq:chain}
are equalities. To recover $L$ we must exclude nonzero lattice
points in the open cube $(-1/2,1/2)^d$ in the coordinates of
Proposition~\ref{prop:recovery}. The same estimate will prove
positive definiteness in the converse construction.
Write $\|w\|_\infty=\max_i|w_i|$.

\begin{lemma}\label{lem:cube}
Let $L$ be a lattice in $\RR^d$ containing $\ZZ^d$. Take the data of
Lemma~\ref{lem:tight} and define $\Phi,\Delta,T$ by~\eqref{eq:tight}.
Suppose $\Delta\ge0$ on $L$ and $T$ is finite and contains all $s_\sigma$.
Then $K$ is positive definite and $L\cap(-1/2,1/2)^d=\{0\}$.
\end{lemma}
\begin{proof}
For $x,y\in[0,1]$, splitting into the cases $x+y\le1$ and $x+y>1$ gives
\[
 h(x)+h(y)-h(x+y)=2\min\{xy,(1-x)(1-y)\}\ge0.
\]
Since the weights are positive, this and the triangle inequality
give subadditivity of $\Phi$. For $w\in L$ we obtain
\[
 K[s_\sigma]=\Phi(s_\sigma)\le\Phi(s_\sigma-w)+\Phi(w)
                                  \le K[s_\sigma-w]+K[w].
\]
Expanding the right-hand side and varying the signs gives
\[
 K[w]\ge\max_\sigma K(s_\sigma,w)=\tfrac12\sum_i |K(e_i,w)|.
\]
We have $0\le\Delta(w)\le K[w]$ for all $w\in L$. Since
$\ZZ^d\subseteq L$, homogeneity and continuity make $K$ positive
semidefinite on $\RR^d$.
For $0\ne w\in L$ we have $K[w]>0$, since otherwise every integer
multiple of $w$ would lie in the finite set $T$.
For such a $w$ and any $v\in\ker K$ we have
\[
 0<K[w]=K(w,w-v)\le\|w-v\|_\infty\sum_i|K(e_i,w)|
                \le 2\|w-v\|_\infty K[w].
\]
Hence $\|w-v\|_\infty\ge1/2$. Taking $v=0$ proves the assertion
about the cube.

If the kernel contained a nonzero $v$, we could scale it so that
$1/2<\|v\|_\infty<1$
and no coordinate had absolute value $1/2$. Only finitely many
scales in this range are excluded. Rounding each coordinate to the
nearest integer would give a nonzero integer vector at distance
less than $1/2$ from $v$ in the sup norm, a contradiction.
\end{proof}

\begin{proposition}[Recovery of the lattice]\label{prop:recovery}
Suppose~\eqref{eq:equality} holds. Fix any row basis and lifts as
in Lemma~\ref{lem:selection}. Choose a hyperplane $H$ and a circuit
$\{\xi_1,\ldots,\xi_d\}$ as in~\eqref{eq:split}, ordering the
circuit arbitrarily. Then $u_{\xi_1},\ldots,u_{\xi_d}$ form a
real basis of $W^\perp$. In this basis
\[
 L=L_*,\qquad \{\pm u_b\mid b\in B\}=\mathcal C\subseteq T,
 \qquad \rank E_{\mathcal C}=M_d .
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:paths} to $S=B$ with directions
$\xi_1,\ldots,\xi_d$. For $z\in G\setminus H$ the paths starting
at $z$ and $z+\xi_1$ stay in $G\setminus H\subset B$, since
each $\xi_i$ lies in $H$. Thus
\[
                  2u_z=\sum_{i=1}^d\pm u_{\xi_i} .
\]
The coset $G\setminus H$ spans $G$, since its differences fill $H$.
Lifts of a basis of $G$ are independent over $\RR$, as observed
before Lemma~\ref{lem:paths}. Thus the $u_z$ span $W^\perp$, and the
$d$ vectors $u_{\xi_i}$ form a real basis. In this basis each $u_z$ is
some $s_\sigma$. Distinct classes $z$ give distinct opposite pairs,
so all $2^{d-1}$ pairs occur. Together with the circuit lifts and
their negatives they give $\mathcal C\subseteq T$. The rows of
$E_{\mathcal C}$ are precisely the selected basis, of size $M_d$.

The $u_{\xi_i}$ need not be orthogonal. Their integer span in these
coordinates is $\ZZ^d$, and adjoining $\mathbf 1/2$ gives
$L_*\subseteq L$. Since $\mathcal C$ maps onto $B$ modulo
$2L$ and $B$ spans $G$, we have $L=L_*+2L$.

By Lemma~\ref{lem:fibres}, $\Delta\ge0$ and $T$ is finite.
Since $\mathcal C\subseteq T$, Lemma~\ref{lem:cube} applies.
Every $w\in L\setminus\ZZ^d$ has a coordinate in $\tfrac12+\ZZ$.
Otherwise subtracting the nearest integers would give a nonzero
point of $L$ in $(-1/2,1/2)^d$. Thus doubling a nonintegral
lattice point strictly decreases the number of nonintegral
coordinates. It follows that
\[
 2^dL\subseteq\ZZ^d\subseteq L_*,\qquad
 L=L_*+2L=\cdots=L_*+2^dL=L_*.
\]
\end{proof}

To apply~\eqref{eq:exact} we still need to show that
$T=\{0\}\cup\mathcal C$. The next lemma also constructs the empty
sphere from data on $\mathcal C$ alone.

\begin{lemma}[A finite criterion for an empty sphere]\label{lem:empty}
Let $d\ge4$ and $L=L_*$. In~\eqref{eq:tight} take any real quadratic
form $K$, a real linear form $g$, homomorphisms
$p_a\colon L_*\to\RR/\ZZ$ and weights $m_a>0$.
If $\Delta$ vanishes on $\mathcal C$ and $\rank E_{\mathcal C}=M_d$,
then $K$ is positive definite and
\[
 \Delta\ge0\quad\text{on }L_*,\qquad T=\{0\}\cup\mathcal C .
\]
Equip $\RR^q\oplus\RR^d$ with the squared norm
$\sum_a m_a x_a^2+K[t]$. On the lattice $\Lambda$ defined by
\eqref{eq:congruences}, the zeros of $F$ are the vertices of a
full-dimensional Delaunay polytope. Their differences generate
$\Lambda$.
\end{lemma}
\begin{proof}
We shall use Lemma~\ref{lem:tight} to reduce the sup norm.
First consider $\|t\|_\infty\le1$.
Apart from the vectors $s_\sigma$, where $\Delta$ vanishes by
hypothesis, these lattice points form $\{0,\pm1\}^d$.

Write $\operatorname{supp}u=\{i\mid u_i\ne0\}$.
Take $u,v\in\{0,\pm1\}^d$ with disjoint supports. Choose
$s=s_\sigma$ so that $\sigma$ agrees with $u$ and $v$ on their
respective supports. Apply~\eqref{eq:inequality} to
$u+v,s-u,s-v$. Their sum is $2s$, and the four resulting vectors
are $s,s-u-v,u,v$. Since $s,s-u-v,s-u,s-v$ all belong to
$\mathcal C$, we obtain
\[
                 \Delta(u+v)\ge\Delta(u)+\Delta(v).
\]
Adding one vector $\pm e_i$ at a time proves
$\Delta\ge0$ on $\{0,\pm1\}^d$.

Suppose $u=\pm e_i$, $v=\pm e_j$ with $i\ne j$ and
$\Delta(u+v)=0$. Then equality holds above for every choice
of the remaining signs. By~\eqref{eq:halfsum},
\[
 E(s)+E(s-u-v)-E(s-u)-E(s-v)=E(u+v)-E(u)-E(v).
\]
Write this equation first with all remaining signs positive and
then with just one of them reversed. Each left-hand side uses
all four sign patterns in positions $i,j$. The two strings of
remaining signs are distinct and are not negatives of one another,
since $d-2\ge2$. Subtracting the equations gives a relation among eight
distinct rows of $E_{\mathcal C}$, contrary to full row rank.
By splitting off two nonzero coordinates, we conclude that
$\Delta(u)>0$ whenever $u\in\{0,\pm1\}^d$ has support of size
at least two.

We prove $\Delta(t)>0$ for $R=\|t\|_\infty>1$ by induction on
the integer $2R$. We choose $y,z\in\{0\}\cup\mathcal C$ so that
$t+y+z\in2\ZZ^d$. For $t\in\ZZ^d$ take
\[
          y_i=\tfrac12,\qquad z_i=-\tfrac12(-1)^{t_i}.
\]
For $t\in\ZZ^d+\mathbf1/2$, if some $|t_j|=1/2$, choose one
such $j$ and set $z=\operatorname{sgn}(t_j)e_j$. Otherwise set
$z=0$. Now choose each $y_i\in\{\pm1/2\}$ so that $t_i+y_i+z_i$
is even.

Apply Lemma~\ref{lem:tight} to $t,y,z$. Since
$\Delta(y)=\Delta(z)=0$, we have
$\Delta(t)\ge\sum_{i=0}^3\Delta(w_i)$. The $2w_i$ and their
negatives give the eight sums $\pm t\pm y\pm z$ with multiplicities.
Hence
\[
 2\max_i\|w_i\|_\infty
 =\max_j\bigl(|t_j|+|y_j|+|z_j|\bigr)
 =\begin{cases}
    R+1 & t\in\ZZ^d,\\
    R+1/2 & t\in\ZZ^d+\mathbf1/2 .
  \end{cases}
\]
Indeed, in the second case a nonzero $z_j$ gives
$|t_j|+|y_j|+|z_j|=2\le R+1/2$.
All four norms are less than $R$, so all four terms are nonnegative.
For $R>3/2$ at least one norm exceeds $1$, giving a positive term
by induction.

For $R=3/2$ our choice of $z$ ensures that $t+z$ has at least two
coordinates of absolute value $3/2$. Since $t+y+z\in2\ZZ^d$,
$w_0=(t+y+z)/2\in\{0,\pm1\}^d$ has entries $\pm1$ in
these positions, so $\Delta(w_0)>0$.

We have proved $\Delta\ge0$ and $T=\{0\}\cup\mathcal C$.
Lemma~\ref{lem:cube} now gives positive definiteness of $K$.
With this metric, $F=0$ defines a sphere, empty by
Lemma~\ref{lem:fibres}. The vectors
$e_i$ and $\mathbf1/2$ in $T$ generate $L_*$, so by~\eqref{eq:generation}
the differences of the lattice zeros of $F$ generate $\Lambda$.
These zeros therefore affinely span the space, and strict convexity
of the ball makes each of them a vertex.
\end{proof}

\begin{lemma}[Central symmetry]\label{lem:symmetry}
Under the hypotheses of Lemma~\ref{lem:empty}, the polytope is
centrally symmetric if and only if $g=0$.
\end{lemma}
\begin{proof}
If $g=0$, then $c\in W$ and~\eqref{eq:centre} gives central symmetry.
Conversely, suppose $P$ is centrally symmetric. Put $w=2\pi c$,
so that $g(t)=K(w,t)$. Reflection in $c$ gives $w-\pi V=\pi V$.
In particular $w\in\pi V$ since $0\in\pi V$.

By~\eqref{eq:fibres} and Lemma~\ref{lem:empty},
$\pi V\subseteq\{0\}\cup\mathcal C$ and $\pi V$ meets every pair
$\{v,-v\}$ in $\mathcal C$. Suppose $w\ne0$.
For $w=\pm e_i$ take $v=e_j$ with $j\ne i$.
For $w=s_\sigma$ choose $i\ne j$ and put
$v=w-\sigma_i e_i-\sigma_j e_j$. Then
$w+v=\sum_{k\notin\{i,j\}}\sigma_k e_k$.
In both cases $v\in\mathcal C$ and $w\pm v$ are integral with at
least two nonzero coordinates since $d\ge4$. Thus
$\{w-v,w+v\}\cap\pi V=\varnothing$, contradicting $w-\pi V=\pi V$.
Hence $w=0$ and $g=0$.
\end{proof}

\section{Parameters for a given box}\label{sec:parameters}

Fix $d\ge4$. By Proposition~\ref{prop:recovery}, every case
of~\eqref{eq:equality} admits real coordinates on $W^\perp$ in which
$L=L_*$ and
\begin{equation}\label{eq:finite}
            \Delta|_{\mathcal C}=0,\qquad \rank E_{\mathcal C}=M_d .
\end{equation}
Conversely, on $L_*$ with positive weights these two conditions suffice
to construct a Delaunay polytope by Lemma~\ref{lem:empty}.
In either direction that lemma gives $T=\{0\}\cup\mathcal C$.
Thus $E_T=E_{\mathcal C}$ has full row rank, and the lower bound
in~\eqref{eq:evaluation} is $q-H_d+\varepsilon$.
By~\eqref{eq:exact}, equality holds exactly when all the
codimensions on the right vanish. Substituting for $T$
in~\eqref{eq:spaces} gives the two spanning conditions
\begin{equation}\label{eq:spanning}
 \Span_{\RR}(\mathcal C\cap\ker p_a)=\RR^d\quad(1\le a\le q),
 \qquad \Span_{\RR}(\mathcal C\cap\ker g)=\ker g .
\end{equation}
These conditions restrict the homomorphisms and the direction of a
nonzero $g$ to finite lists before we solve~\eqref{eq:finite}.

\begin{enumerate}
\item The first condition requires $p_a$ to vanish on $d$
      linearly independent vectors $v_1,\ldots,v_d\in\mathcal C$.
      Put $L'=\sum_{i=1}^d\ZZ v_i$ and $n=[L_*:L']<\infty$.
      Since $nL_*\subseteq L'$, each such $p_a$ is the quotient
      map $L_*\to L_*/L'$ followed by an arbitrary homomorphism
      to $\tfrac1n\ZZ/\ZZ$.
      Varying $L'$ gives a finite list from which to choose each
      $p_a$ independently, allowing repetitions and the zero map.
      The homomorphism on the quotient fixes $p_a(\mathbf1/2)$, whereas
      the equation $2p_a(\mathbf1/2)=\sum_i p_a(e_i)$ alone leaves two
      possibilities in $\RR/\ZZ$.
\item If $g=0$, the coordinate vectors span $\ker g$. For any
      nonzero real linear form $g$ on $\RR^d$, write
      \[
        g=\lambda g_0,\qquad
        \lambda=\max_{v\in\mathcal C}|g(v)|>0,\qquad
        \max_{v\in\mathcal C}|g_0(v)|=1 .
      \]
      The second spanning condition holds precisely when $\ker g$
      contains $d-1$ independent vectors of $\mathcal C$. Each such
      choice determines a line of linear forms. Include both normalised
      forms on each line. They have rational coefficients since
      $\mathcal C$ consists of rational vectors and spans $\RR^d$.
\end{enumerate}

The discrete data consist of the ordered tuple $(p_1,\ldots,p_q)$
and the choice of either $g=0$ or one of the normalised forms $g_0$.
For fixed data we eliminate $K$ from $K[t]=\Phi(t)$ on $\mathcal C$.

For any even function $b\colon\mathcal C\to\RR$ and symmetric
matrix $K$, the equations $K[t]=b(t)$ on $\mathcal C$ amount to
\[
 K_{ii}=b(e_i),\qquad
 b(s_\sigma)=\tfrac14\sum_i b(e_i)
             +\tfrac12\sum_{i<j}K_{ij}\sigma_i\sigma_j .
\]
To isolate the off-diagonal entries, take the Fourier coefficients
of $\sigma\mapsto b(s_\sigma)$,
\[
 \sigma_S=\prod_{i\in S}\sigma_i,\qquad
 \widehat b(S)=2^{-d}\sum_{\sigma\in\{\pm1\}^d} b(s_\sigma)\sigma_S .
\]
Here $S$ ranges over all subsets of $[d]$ and $\sigma_\varnothing=1$.
To test whether such a $K$ exists, put
$\mathcal S=\{S\subseteq[d]\mid |S|\ge4,\ |S|\equiv0\pmod2\}$
and define
\begin{equation}\label{eq:residual}
\begin{aligned}
 \mathcal R(b)&=\left(\widehat b(\varnothing)-\tfrac14\sum_i b(e_i),
                   \bigl(\widehat b(S)\bigr)_{S\in\mathcal S}\right)^{\mathsf T},\\
 A&=\bigl(\mathcal R(h\circ p_1),\ldots,\mathcal R(h\circ p_q)\bigr)
                   \in\RR^{H_d\times q}.
\end{aligned}
\end{equation}
We restrict the arguments of $\mathcal R$ to $\mathcal C$ throughout.

\Needspace{12\baselineskip}
\begin{proposition}[Eliminating the quadratic form]\label{prop:data}
On the space of even real functions on $\mathcal C$, the map
$\mathcal R$ is onto $\RR^{H_d}$. Its kernel consists of the
restrictions of homogeneous quadratic forms to $\mathcal C$. Thus
$\rank E_{\mathcal C}=\binom{d+1}2+\rank A$.

For any $m=(m_1,\ldots,m_q)^{\mathsf T}\in\RR^q$ and any real linear
form $g$ on $\RR^d$, define $\Phi$ by~\eqref{eq:tight}. Then
$\mathcal R(\Phi)=Am+\mathcal R(|g|)$. A quadratic form $K$
with $K[t]=\Phi(t)$ for all $t\in\mathcal C$ exists if and only if
\begin{equation}\label{eq:weights}
 \begin{aligned}
                Am&=0 &&\text{if }g=0,\\
 \bigl[\,A\ \ \mathcal R(|g_0|)\,\bigr]
     \begin{pmatrix}m\\ \lambda\end{pmatrix}
                  &=0 &&\text{if }g=\lambda g_0,\ \lambda>0.
 \end{aligned}
\end{equation}
When it exists, $K$ is unique and has entries
\begin{equation}\label{eq:metric}
 K_{ii}=\Phi(e_i),\qquad K_{ij}=2\widehat\Phi(\{i,j\})\quad(i\ne j).
\end{equation}
At any positive solution the coefficient matrix in~\eqref{eq:weights}
has the same rank as $A$.
\end{proposition}

\begin{proof}
For the uniform probability measure on $\{\pm1\}^d$ the $2^d$ products
$\sigma_S$, $S\subseteq[d]$, form an orthonormal basis of all
real functions on the cube. Indeed, each has square one, and
the product of two distinct ones has mean zero since some sign
occurs just once. As $b$ is even, reversing all signs shows that
$\widehat b(S)=0$ for odd $|S|$.

In the expansion of $K[s_\sigma]$ above, the coefficient of
$\sigma_i\sigma_j$ for $i<j$ is $K_{ij}/2$. Hence the values
$b(e_i)$ and the coefficients of degree two determine $K$
uniquely. The remaining conditions are precisely $\mathcal R(b)=0$.
Thus $\ker\mathcal R$ has dimension $\binom{d+1}2$.
Even functions on $\mathcal C$ have one value per opposite pair, so
\[
 \rank\mathcal R=M_d-\binom{d+1}2
 =2^{d-1}-\binom d2=1+|\mathcal S|=H_d .
\]
The quadratic columns of $E_{\mathcal C}$ span $\ker\mathcal R$,
and the images of the remaining columns under $\mathcal R$ form
$A$. This proves the rank formula. Taking $b=\Phi$ and using
$|g|=\lambda|g_0|$ when $g\ne0$ gives~\eqref{eq:weights}
and~\eqref{eq:metric}. In the second case, at a positive solution
the extra column is $-Am/\lambda$, so it does not increase the rank.
\end{proof}

\begin{theorem}[Parameters at equality]\label{thm:parameters}
Fix $d\ge4$ and $q\ge0$. The following construction gives exactly
the $(q+d)$-dimensional Delaunay polytopes with a specified
$q$-dimensional box for which~\eqref{eq:equality} holds, up to a
choice of real coordinates on $W^\perp$.

Choose discrete data from the lists above with $\rank A=H_d$.
Take all solutions of~\eqref{eq:weights} with $m_a>0$ for all $a$
and $\lambda>0$ if $g\ne0$.
Recover $K$ from~\eqref{eq:metric}
and use the lattice and metric of Lemma~\ref{lem:empty}.

The vertex differences generate $\Lambda$, and $\pi\Lambda=L_*$.
The projection $\pi V$ is given by~\eqref{eq:projection} and
the fibres by Lemma~\ref{lem:fibres}.
The polytope is centrally symmetric exactly when $g=0$.

For fixed discrete data satisfying the rank requirement, the cone
of positive solutions, if nonempty, has dimension
$q+\varepsilon-H_d=\rho$. In the perfect case
the homomorphisms $p_a$ are nonzero and pairwise distinct, and
the discrete data determine the metric up~to~scale.
\end{theorem}

\begin{proof}
By the reduction at the start of this section, it remains to
impose~\eqref{eq:finite} on the listed data. By Proposition~\ref{prop:data}
this is equivalent to~\eqref{eq:weights} and $\rank A=H_d$, with
$K$ given by~\eqref{eq:metric}. For positive weights,
Lemma~\ref{lem:empty} gives $\Span_{\ZZ}(V-V)=\Lambda$.
Lemmas~\ref{lem:fibres} and~\ref{lem:symmetry} give the projection,
the fibres and the criterion for central symmetry.

The dimension follows from rank--nullity, since the positive
solutions form a relatively open subset of the kernel in~\eqref{eq:weights}.
For $\rho=1$ all solutions in this cone are positive multiples of
one another. A zero column or two equal columns would put a
coordinate vector or a difference of two
coordinate vectors in the kernel, independent of a strictly positive
solution since $q+\varepsilon=H_d+1>1$. Thus the $p_a$ are nonzero
and pairwise distinct. By~\eqref{eq:metric}, multiplying all the
unknowns by $s>0$ multiplies the inner product by $s$ and all
distances by $\sqrt{s}$.
\end{proof}

The parametrisation need not be unique. Permuting the box coordinates
along with their homomorphisms and weights gives an isometric polytope.

\Needspace{11\baselineskip}
\section{Sharpness at fixed codimension}\label{sec:sharpness}

Fix $d\ge4$. For a polytope satisfying~\eqref{eq:equality}
without central symmetry, we can replace the linear term by an
extra box coordinate. This embeds the polytope in a centrally
symmetric one of the same perfection rank and box codimension.

\begin{lemma}[Exchanging a linear term and a box coordinate]\label{lem:exchange}
Let $g_0$ be any normalised form on the list in
Section~\ref{sec:parameters}, and put $p(t)=g_0(t)\bmod1$ on $L_*$.
Fix $k$ box coordinates $x=(x_1,\ldots,x_k)$ with homomorphisms
$p_a\colon L_*\to\RR/\ZZ$ and weights $m_a>0$. Let $\lambda>0$.
The first of the following choices satisfies the conditions of
Theorem~\ref{thm:parameters} if and only if the second does.
\begin{enumerate}
\item Add a box coordinate $x_{k+1}$ with homomorphism $p$
      and weight $\lambda$, and set $g=0$.
\item Keep the given coordinates and set $g=\lambda g_0$.
\end{enumerate}
When these conditions hold, the two polytopes have the same
perfection rank. Use subscripts $1,2$ for the two choices.
The isometric embedding $\iota(x,t)=(x,g_0(t),t)$ satisfies
\[
 \begin{gathered}
  K_2[t]=K_1[t]+\lambda g_0(t)^2,\qquad F_1\circ\iota=F_2,\\
  \iota(\Lambda_2)=\Lambda_1\cap\{x_{k+1}=g_0(t)\},\qquad
  \iota(V_2)=V_1\cap\{x_{k+1}=g_0(t)\}.
 \end{gathered}
\]
\end{lemma}

\begin{proof}
By normalisation and symmetry we can choose $v\in\mathcal C$
with $g_0(v)=1$. By the second condition in~\eqref{eq:spanning},
$\mathcal C\cap\ker g_0$ spans $\ker g_0$. Adjoining $v$ gives a
spanning set for $\RR^d$ contained in $\ker p$. The conditions on
the $p_a$ are unchanged, and the second condition holds for both
$0$ and $\lambda g_0$.

On $\mathcal C$ we have $|g_0(t)|\le1$, so~\eqref{eq:unit} gives
\begin{equation}\label{eq:exchange}
 \Phi_2(t)-\Phi_1(t)
 =\lambda\bigl(|g_0(t)|-h(p(t))\bigr)=\lambda g_0(t)^2 .
\end{equation}
Since $\mathcal R$ annihilates quadratic forms,
\[
 \mathcal R(h\circ p)=\mathcal R(|g_0|),\qquad
 A_1=\bigl[\,A_2\ \ \mathcal R(|g_0|)\,\bigr].
\]
The two systems in~\eqref{eq:weights} therefore coincide.
At their common positive solutions, Proposition~\ref{prop:data}
gives $\rank A_1=\rank A_2$, proving the equivalence.
Theorem~\ref{thm:parameters} gives perfection rank $k+1-H_d$
in both cases, since $(q,\varepsilon)$ is $(k+1,0)$ or $(k,1)$.

By uniqueness in Proposition~\ref{prop:data},
\eqref{eq:exchange} gives $K_2[t]-K_1[t]=\lambda g_0(t)^2$
on $\RR^d$. Hence $\iota$ is isometric. The extra congruence
in~\eqref{eq:congruences} holds automatically for $x_{k+1}=g_0(t)$.
Substituting $K_1[t]+\lambda f(g_0(t))=K_2[t]-\lambda g_0(t)$
in~\eqref{eq:sphere} gives $F_1\circ\iota=F_2$ and thus the
assertion about the vertices.
\end{proof}

For $(x,x_{k+1},t)\in V_1$ we have $0\le x_{k+1}\le1$ and
$t\in\{0\}\cup\mathcal C$ by Lemma~\ref{lem:fibres} and~\eqref{eq:projection}.
Since $|g_0(t)|\le1$, the congruence in~\eqref{eq:congruences} gives
\[
 j=x_{k+1}-g_0(t)\in\{-1,0,1,2\}.
\]
Reflection in the circumcentre sends layer $j$ to layer $1-j$,
taking $\iota(V_2)$ in layer~$0$ onto the vertices in layer~$1$.
For $v\in\mathcal C$ with $g_0(v)=1$, the choices $x_{k+1}=0$
over $v$ and $x_{k+1}=1$ over $-v$ give vertices in layers $-1$
and $2$, respectively. Compare the dimension-raising construction
of Dutour Sikiri\'c and Rybnikov \cite[Theorem~5.1(ii)]{DR14},
in which the perfection rank cannot increase.

\Needspace{7\baselineskip}
\begin{corollary}[Maximum box dimension]\label{cor:sharpness}
For each $d\ge4$, the largest possible dimension of an orthogonal
box of codimension $d$ in a perfect Delaunay polytope is $H_d+1$.
A centrally symmetric polytope attains this bound. Among perfect
polytopes without central symmetry the maximum is $H_d$.
\end{corollary}

\begin{proof}
For a perfect polytope, Theorem~\ref{thm:rank} gives
$q\le H_d+1-\varepsilon$. If the polytope is not centrally
symmetric, the observation following~\eqref{eq:centre} gives
$c\notin W$ and hence $\varepsilon=1$.

We first construct the centrally symmetric example. Our aim is to
cancel the Fourier coefficients of even degree at least four one
at a time, then adjust the constant term with an extra coordinate.
Put $a=1/(d-2)$ and take the following $H_d$ homomorphisms
$L_*\to\RR/\ZZ$, given modulo one.
\begin{equation}\label{eq:construction}
 p_*(t)=t_1+a\sum_i t_i,\qquad
 p_S(t)=\frac12\sum_{i\in S}(t_i-t_1)
 \quad(S\in\mathcal S).
\end{equation}
Use Lemma~\ref{lem:exchange} with $k=H_d$ and $g_0(t)=t_1$.
Indeed, $|t_1|$ has maximum one on $\mathcal C$, and
$e_2,\ldots,e_d$ span $\ker g_0$. In the first model the extra
homomorphism is \mbox{$p_0(t)=t_1\bmod1$} with weight $\lambda$.
Write $m_*$ and $m_S$ for the weights of $p_*$ and $p_S$,
respectively. By homogeneity of~\eqref{eq:weights} we may take $m_*=1$.

We check the spanning conditions. Write $z=\sum_i\sigma_i$ and
$s=s_{\mathbf1}$. Then
\[
 p_*(s_\sigma)\equiv(\sigma_1+az)/2\equiv(1+az)/2\pmod1 .
\]
A single minus sign gives $z=d-2$, so $s-e_i\in\ker p_*$ for
every $i$. Since $\sum_i(s-e_i)=(d-2)s$, the span of these
vectors contains $s$ and hence all the $e_i$.
For $S\in\mathcal S$, evenness of $|S|$ gives
\[
 p_S(s_\sigma)\equiv\tfrac14\sum_{i\in S}(\sigma_i-\sigma_1)
 \equiv\tfrac12\,\#\{i\in S\mid\sigma_i=-1\}
 \equiv\frac{1-\sigma_S}{4}\pmod1 .
\]
Thus $h(p_S(s_\sigma))=(1-\sigma_S)/8$ and
$p_S(s_\sigma)=0$ whenever $\sigma_S=1$. In particular,
$\mathcal C\cap\ker p_S$ contains
\[
 s,\qquad s-e_i\quad(i\notin S),\qquad
 s-e_i-e_j\quad(i,j\in S,\ i\ne j).
\]
Their real span therefore contains $e_i$ for $i\notin S$
and $e_i+e_j$ for distinct $i,j\in S$. Since $|S|\ge4$, we
can recover each $e_i$ with $i\in S$ from the three pairwise
sums of $e_i,e_j,e_k$ for distinct $i,j,k\in S$, as in the
four-element circuit argument in Section~\ref{sec:binary}.

To find the weights, note that $h\circ p_0$ vanishes on the $e_i$
and equals $1/4$ on the $s_\sigma$. The number $(1+az)/2$ lies in $[0,1]$
except at the two constant sign vectors, where it is $-a$ or $1+a$.
At these two points, reducing the argument modulo one before
evaluating $x(1-x)$ changes $-a(1+a)$ to $a(1-a)$. Thus
\[
 \Phi_1(s_\sigma)=\frac{1+\lambda-a^2z^2}{4}
      +2a\mathbf1_{\{|z|=d\}}
      +\frac18\sum_{S\in\mathcal S}m_S(1-\sigma_S).
\]
We have $z^2=d+2\sum_{i<j}\sigma_i\sigma_j$. At the two exceptional
vectors every even product of signs is one. Thus for $R\in\mathcal S$
the corresponding row of~\eqref{eq:weights} gives
\[
 0=\widehat{\Phi_1}(R)=2^{2-d}a-\frac{m_R}{8},
 \qquad m_R=2^{5-d}a=:b .
\]
These rows of $A_1$ give $-I/8$ in the columns indexed by
$S\in\mathcal S$. Since the $p_0$ column is
$\mathcal R(h\circ p_0)=(1/4,0,\ldots,0)^{\mathsf T}$,
we have $\rank A_1=1+|\mathcal S|=H_d$.

At each $e_i$ we have $p_*(e_i)\equiv a$ and
$p_S(e_i)\equiv\tfrac12\mathbf1_{\{i\in S\}}\pmod1$ since $|S|$ is even.
Of the $2^{d-2}$ even subsets containing $i$, exactly $d-1$ are pairs.
By~\eqref{eq:metric}, the only possible entries of $K_1$ are
\[
 \begin{aligned}
 (K_1)_{ii}&=\Phi_1(e_i)=a-a^2+\tfrac b4(2^{d-2}-d+1),\\
 (K_1)_{ij}&=2\widehat{\Phi_1}(\{i,j\})
    =2\bigl(-a^2/2+2^{2-d}a\bigr)=b/4-a^2\qquad(i\ne j).
 \end{aligned}
\]
Since $2^{d-4}b=2a$, these entries give
\begin{equation}\label{eq:constructedmetric}
 K_1[t]=\left(3a-\frac{db}{4}\right)\sum_i t_i^2
       +\left(\frac b4-a^2\right)\Bigl(\sum_i t_i\Bigr)^2 .
\end{equation}
The difference $\Phi_1(s_\sigma)-K_1[s_\sigma]$ is now constant,
so it suffices to evaluate it at $s$. We require
\[
 a-a^2+\frac{\lambda}{4}
 =\Phi_1(s)=K_1[s]=\frac{3ad-a^2d^2}{4}.
\]
Using $(d-2)a=1$, we obtain
$\lambda=(3d-4)a-(d^2-4)a^2=2(d-3)a>0$.
Theorem~\ref{thm:parameters} and Lemma~\ref{lem:exchange} now
give a centrally symmetric example with $q=H_d+1$ and an example
without central symmetry with $q=H_d$ and $g(t)=\lambda t_1$.
Both have $\rho=q+\varepsilon-H_d=1$.
\end{proof}

For each $\varepsilon\in\{0,1\}$ the linear bound in~\eqref{eq:rank}
is attained for every $q\ge H_d+1-\varepsilon$.
Start with the corresponding example above. For each additional
box coordinate $x_j$ take $p_j=0$ and any $m_j>0$. Then $\ker p_j$
contains $\mathcal C$ and $h(0)=0$, so the new column of $A$ is
zero and $\Phi$ and $K$ are unchanged.
By Theorem~\ref{thm:parameters}, each new coordinate increases
the perfection rank by one.

\section{Consequences in low dimensions}\label{sec:low}

To apply the rank bound when no box is given, we find one by
counting sums of pairs of vertices modulo $2\Lambda$.

\begin{lemma}[Finding boxes]\label{lem:boxes}
If $\binom{|V|}{2}>2^r-1$, then $V$ contains the corners of a
rectangle. If $P$ is centrally symmetric and
$\binom{|V|/2}{2}>2^r-1$, then $V$ contains the corners of a
three-dimensional orthogonal box.
\end{lemma}
\begin{proof}
For the rectangle use all vertices. For the three-dimensional
box take a hyperplane through $c$ avoiding the vertices, and use
the vertices in one open half-space. By central symmetry these
are exactly $|V|/2$ in number. Their choice ensures that any
four of them have centroid different from $c$.

Two distinct vertices cannot agree modulo $2\Lambda$, since their
midpoint would then be a lattice point inside the sphere.
Their sum represents one of the $2^r-1$ nonzero classes.

Thus two distinct unordered pairs satisfy
\mbox{$z_0+z_1\equiv z_2+z_3\pmod{2\Lambda}$}.
They cannot share a vertex, since the other two would then agree
modulo $2\Lambda$. The centroid $b$ of the four vertices satisfies
$2b=\tfrac12\sum_{i=0}^3z_i\in\Lambda$, so reflection in $b$
preserves the lattice.

\Needspace{10\baselineskip}
Applying~\eqref{eq:four} to $z\mapsto\|z-c\|^2$ gives
\[
 \sum_{i=0}^3\bigl(\|2b-z_i-c\|^2-\|z_i-c\|^2\bigr)=0 .
\]
Each summand is nonnegative by emptiness, so the four reflected
points are vertices. Since $b$ is inside the sphere, the four
segments $[z_i,2b-z_i]$ include at least two distinct chords.
Write $b\pm u,b\pm v$ for the endpoints of two such chords.
Adding and subtracting the equations
$\|b-c\pm w\|^2=\|z_0-c\|^2$ for $w=u,v$ gives
\[
 w\perp(c-b),\qquad \|w\|^2=\|z_0-c\|^2-\|b-c\|^2 .
\]
Thus $\langle u+v,u-v\rangle=\|u\|^2-\|v\|^2=0$,
so the four endpoints form a rectangle $R$.
For a related translation argument when two midpoints differ by a lattice vector,
see Garber \cite[Lemma~3.4]{Gar25}.

For the three-dimensional box we have $b\ne c$ by the choice of
half-space. The vector $2(c-b)$ is therefore nonzero and perpendicular
to the plane of $R$. By central symmetry, $R$ and
$2c-R=R+2(c-b)$ give the required box.
\end{proof}

\begin{proposition}[Reduction to codimension four]\label{prop:reduction}
Let $P$ be perfect with $r>1$. Then $r\ge6$. In dimension six
there is a box satisfying~\eqref{eq:equality} with
$(q,d,\varepsilon)=(2,4,1)$. In dimension seven every three-dimensional
box gives equality with $(q,d,\varepsilon)=(3,4,0)$, and such
a box exists whenever $P$ is centrally symmetric.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:rank} every box has codimension at least four.
Any two vertices give a one-dimensional box, so $r\ge5$.
Evaluation on $V$ of polynomials of degree at most two has
a one-dimensional kernel by perfection. Hence
$|V|\ge\binom{r+2}2-1=r(r+3)/2$, the bounded case of
\cite[Proposition~3.6]{DS17}.
In dimensions five and six this gives at least $20$ and $27$
vertices, respectively, so Lemma~\ref{lem:boxes} gives a rectangle
in either case. This rules out dimension five.

In dimensions six and seven a centrally symmetric example has at
least $14$ and $18$ opposite pairs, respectively, since the vertex
counts are even and at least $27$ and $35$. As $\binom{14}2>63$
and $\binom{18}2>127$, Lemma~\ref{lem:boxes} gives a three-dimensional
box. Thus in dimension six $P$ lacks central symmetry. For its
rectangle we have $c\notin W$ by the observation
following~\eqref{eq:centre}, so $\rho=1=2-H_4+\varepsilon$ since $H_4=2$.
In dimension seven any three-dimensional box gives
$1=\rho\ge3-H_4+\varepsilon=1+\varepsilon$,
so $\varepsilon=0$ and equality holds.
\end{proof}

\Needspace{6\baselineskip}
\subsection*{The three homomorphisms}
To apply Theorem~\ref{thm:parameters} to the two cases of equality
in Proposition~\ref{prop:reduction}, we partition $\mathcal C$ into
\[
 \mathcal C_0=\{\pm e_i\mid i\in[4]\},\qquad
 \mathcal C_\pm=\{s_\sigma\mid\sigma_{[4]}=\pm1\}.
\]
We use the standard coordinate inner product here, independently
of the metric $K$. Each part
consists of an orthonormal basis and its negatives. Vectors from
different parts have inner product $\pm1/2$.

For $d=4$, the construction in the proof of
Corollary~\ref{cor:sharpness} gives three homomorphisms, written
here modulo one,
\[
 p_0(t)=t_1,\quad
 p_+(t)=p_{[4]}(t)=\tfrac12\sum_i t_i,\quad
 p_-(t)=p_*(t)=p_+(t)-t_1.
\]
Here $2t_1\in\ZZ$ on $L_*$. For $j,k\in\{0,+,-\}$ and
$t\in\mathcal C_k$ we have $p_j(t)=\tfrac12\mathbf1_{\{j\ne k\}}\bmod1$.

\Needspace{10\baselineskip}
For a nonzero homomorphism $p$ on the list in Section~\ref{sec:parameters},
choose $L'=\sum_{i=1}^4\ZZ u_i$ with $u_1,\ldots,u_4\in\mathcal C\cap\ker p$
independent, using the first condition in~\eqref{eq:spanning}.
Since $L'\subseteq\ker p\subsetneq L_*$ and $L_*$ has covolume $1/2$,
Hadamard's inequality gives
\[
 2\le [L_*:L']=2|\det(u_1,u_2,u_3,u_4)|
 \le 2\prod_{i=1}^4\|u_i\|=2 .
\]
Equality forces the four vectors to be orthogonal, so they lie in
one part $\mathcal C_j$. Both $p$ and $p_j$ induce the unique
nonzero homomorphism from the group $L_*/L'$ of order two to
$\RR/\ZZ$. Thus $p=p_j$.

\begin{proposition}[Uniqueness of the two models]\label{prop:models}
Every perfect Delaunay polytope with a box as in
Proposition~\ref{prop:reduction} is one of the two examples in
Section~\ref{sec:sharpness} for $d=4$, up to a change of coordinates
on $W^\perp$, a permutation of the box edges and a common rescaling.
In dimension seven use box coordinates $x_0,x_+,x_-$ corresponding
to $p_0,p_+,p_-$. The embedding of Lemma~\ref{lem:exchange} identifies
the vertices of the six-dimensional model with those satisfying
$x_0=t_1$ in the seven-dimensional model.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:reduction}, in dimension seven we have
$q=3$ and $g=0$. In dimension six we have $q=2$ and
$g=\lambda g_0\ne0$, with $g_0$ normalised as in
Section~\ref{sec:parameters}. In this case use
Lemma~\ref{lem:exchange} to add a box coordinate with homomorphism
$g_0\bmod1$ and weight $\lambda$.

In both cases we now have a seven-dimensional perfect polytope with
three box coordinates. By Theorem~\ref{thm:parameters} the three
homomorphisms are nonzero and distinct, so they are $p_0,p_+,p_-$
in some order.

If we started in dimension six, let $p=g_0\bmod1$ be the added
homomorphism. In the standard inner product, $\mathcal C\cap\ker p$
consists of an orthonormal basis and its negatives. Applying the
second condition in~\eqref{eq:spanning} to the original six-dimensional
model gives
\[
 \ker g_0=\Span_{\RR}(\mathcal C\cap\ker g_0),\qquad
 \mathcal C\cap\ker g_0\subseteq\mathcal C\cap\ker p .
\]
Of the four axes determined by $\mathcal C\cap\ker p$, take the
three in $\ker g_0$ as the last three coordinate axes. Orient the
remaining axis so that $g_0$ is positive on its unit vector.
The other sixteen vectors of $\mathcal C$ have inner products $\pm1/2$
with the basis vectors and so give all sixteen sign patterns.
Thus the change of coordinates $t'=Ut$ preserves $\mathcal C$
and its integer span $L_*$. We compose $K$, $g$ and the homomorphisms
with $U^{-1}$. In the new coordinates $\max_{\mathcal C}|g_0|=1$
gives $g_0(t)=t_1$ and hence $p=p_0$. The other two homomorphisms
still satisfy the first spanning condition, so they are $p_+,p_-$
in some order.

After reordering the box coordinates, the discrete data in each
dimension are those of Section~\ref{sec:sharpness} for $d=4$.
Theorem~\ref{thm:parameters} determines the metrics up to scale.
In these coordinates the embedding of Lemma~\ref{lem:exchange}
selects the vertices with $x_0=t_1$.
\end{proof}

Both models are perfect, or \emph{extreme} in the terminology of
Deza, Grishukhin and Laurent \cite[Theorem~8.2 and Remark~8.3]{DGL92}.
We recover the classification by Deza and Dutour
\cite[Corollary~3.2]{DD03} through dimension six and the centrally
symmetric case of Dutour Sikiri\'c's classification in dimension
seven \cite[Theorem~1.1 and p.~1166]{DS17}.

\Needspace{12\baselineskip}
\begin{corollary}[Low-dimensional classification]\label{cor:low}
Up to similarity, the perfect Delaunay polytopes in dimensions one
through six are the segment and the six-dimensional Schl\"afli
polytope $2_{21}$. For a seven-dimensional perfect Delaunay polytope
$P$, the following are equivalent.
\begin{enumerate}
\item $P$ is centrally symmetric.
\item Its vertices include the corners of a three-dimensional
      orthogonal box.
\item $P$ is similar to the Gosset polytope $3_{21}$.
\end{enumerate}
\end{corollary}
\begin{proof}
In dimension one every Delaunay polytope joins consecutive
lattice points and is perfect by the unit cube example in
Section~\ref{sec:fibres}. Proposition~\ref{prop:reduction}
excludes dimensions two through five and gives (1)$\Rightarrow$(2)
in dimension seven. By Proposition~\ref{prop:models} it remains
to identify the two vertex sets.

For $d=4$ the construction in the proof of Corollary~\ref{cor:sharpness}
gives weights $(1,1,1)$ in the order $p_0,p_+,p_-$,
and~\eqref{eq:constructedmetric} gives $K_1[t]=\tfrac12\sum_i t_i^2$.
For $1\le i<j\le8$ let $w_{ij}\in\RR^8$ have entries $3/4$ in
positions $i,j$ and $-1/4$ elsewhere. To obtain $\pm w_{ij}$,
pair positions $i$ and $i+4$ for $1\le i\le4$. The sums encode
$x$ and the differences encode $t$.

For $x=(x_0,x_+,x_-)^{\mathsf T}$ set
\[
 D=\begin{pmatrix}
    1& 1&-1&-1\\
    1&-1& 1&-1\\
    1&-1&-1& 1
   \end{pmatrix},\qquad
 \alpha=D^{\mathsf T}(\mathbf1/2-x),\qquad
 \beta=\begin{pmatrix}t_1+t_2\\ t_1-t_2\\ t_3+t_4\\ t_3-t_4\end{pmatrix}.
\]
Send $(x,t)$ to $Y=\tfrac12(\alpha+\beta,\alpha-\beta)$.
Since $D\mathbf1=0$, we have $Y\in\mathbf1^\perp$.
Write $\delta$ for the difference of corresponding coordinates
of two points. The map doubles squared distances, since $DD^{\mathsf T}=4I$ gives
\[
 \|\delta Y\|^2
 =\tfrac12\bigl(\|\delta\alpha\|^2+\|\delta\beta\|^2\bigr)
 =2\|\delta x\|^2+\sum_i(\delta t_i)^2 .
\]

Let $V_7$ be the image of the vertex set $V$ of this normalised
seven-dimensional model. By~\eqref{eq:projection},
$\pi V=\{0\}\cup\mathcal C$. Over $0$, Lemma~\ref{lem:fibres}
gives $x\in\{0,1\}^3$ and $\beta=0$. If $d_i$ is column $i$
of $D$, the eight sign triples are precisely the $\pm d_i$.
Thus
\[
 \mathbf1-2x=\pm d_i
 \quad\Longrightarrow\quad
 \alpha=\pm D^{\mathsf T}d_i/2=\pm(2e_i-\mathbf1/2)
 \quad\Longrightarrow\quad Y=\pm w_{i,i+4}.
\]

Label the rows of $D$ by $0,+,-$ in that order. Over
$t\in\mathcal C_\ell$ we have
\[
 x_\ell\in\{0,1\},\qquad x_k=\tfrac12\quad(k\ne\ell),\qquad
 \alpha_i=(\tfrac12-x_\ell)D_{\ell i}.
\]
The possible supports of $\beta$ are
\[
 \begin{array}{c|ccc}
  \ell & 0 & + & -\\ \hline
  \operatorname{supp}\beta
    & \{1,2\},\{3,4\} & \{1,3\},\{2,4\} & \{1,4\},\{2,3\}
 \end{array} \,.
\]
For $\ell=0$ this follows from $t=\pm e_i$. For $t=s_\sigma$,
the pairs $(t_1,t_2)$ and $(t_3,t_4)$ each give one nonzero entry
of $\beta$, with $\beta_1\ne0\iff\sigma_1=\sigma_2$ and
$\beta_3\ne0\iff\sigma_3=\sigma_4$.

On each listed support the two entries of row $\ell$ have the same
sign. Negating $(\alpha,\beta)$ if necessary, we may take
$\alpha_i=1/2$ on the support of $\beta$ and $-1/2$ elsewhere.
Each nonzero $\beta_i=\pm1$ gives one $3/4$ and one $-1/4$
in the pair $(Y_i,Y_{i+4})$. The other pairs are
$(-1/4,-1/4)$, so the original $Y$ is $\pm w_{ij}$ for some $i<j$.
By injectivity the fibres give $2^3+2(8+16)=56=2\binom82$ distinct
images, so $V_7=\{\pm w_{ij}\mid 1\le i<j\le8\}$.
The vectors $4Y$ are Coxeter's coordinates for the Gosset
polytope $3_{21}$ \cite[p.~28]{Cox88}. This proves
(2)$\Rightarrow$(3), and $V_7=-V_7$ gives (3)$\Rightarrow$(1).

\Needspace{20\baselineskip}
For $Y\in V_7$ we have
\[
 Y\cdot w_{12}=Y_1+Y_2
 =\tfrac12(\alpha_1+\alpha_2+\beta_1+\beta_2)=\tfrac12-x_0+t_1.
\]
By Proposition~\ref{prop:models} we select the vertices with $x_0=t_1$.
Moving the first two coordinates of $4Y$ to the end gives the
six-dimensional vertex set in Coxeter's coordinates,
\[
 \bigl\{4(Y_3,\ldots,Y_8,Y_1,Y_2)\mid
     Y\in V_7,\ 4Y_1+4Y_2=2\bigr\}.
\]
Coxeter identifies this layer of $3_{21}$ with the Schl\"afli
polytope $2_{21}$ \cite[p.~28, (3.73)]{Cox88}.
\end{proof}

To see the three layers in dimension six, return to the scale of $Y$
and put $y=(x_++x_--1,\ x_+-x_-,\ t_2,t_3,t_4)\in\RR^5$.
For $x_0=t_1$ we obtain
\[
       \|\delta Y\|^2=\|\delta y\|^2+3(\delta t_1)^2 .
\]
At $t_1=0$, the fibre over $0$ gives
the four unit vectors on the first two axes and the fibres over
$\pm e_i$ for $2\le i\le4$ give the other six. At $t_1=1$ the
condition $x_0=t_1$ selects one of the two vertices over $e_1$.

For $t=s_\sigma$ we need $\sigma_1=1$. The coordinate that can
take either value $0$ or $1$ is $x_+$ if
$\sigma_2\sigma_3\sigma_4=1$ and $x_-$ otherwise. Hence
\[
 (2y_1,2y_2)=\pm(1,\sigma_2\sigma_3\sigma_4).
\]
With $e_i$ the standard basis vectors of $\RR^5$, the vertex set
in coordinates $(y,\sqrt3\,t_1)$ is
\[
 \begin{aligned}
 &\{(\pm e_i,0)\mid 1\le i\le5\}\\
 {}\cup{}&
 \left\{\left(\frac{\xi}{2},\frac{\sqrt3}{2}\right)
 \,\middle|\,\xi\in\{\pm1\}^5,\ \prod_{i=1}^5\xi_i=1\right\}\\
 {}\cup{}&\{(0,\sqrt3)\}.
 \end{aligned}
\]
In order of increasing height, the convex hulls
of the three layers are a five-dimensional cross-polytope, a
five-dimensional halfcube and a point, giving the $10+16+1$
description in \cite[Section~6.1]{DER07}.

\end{document}